\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}

\newcommand{\cB}{\mathcal B}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\newcommand{\C}{\mathbb C}
\newcommand{\cF}{\mathcal F}
\newcommand{\len}{\ell}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cV}{\mathcal V}
\newcommand{\chh}{\operatorname{ch}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\one}{\mathbf1}
\newcommand{\ii}{\mathcal I}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\kk}{\mathfrak m}
\newcommand{\VV}{V}
\newcommand{\K}{\mathcal K}

\hypersetup{pdftitle={Minimal equations of Haiman's plane polygraphs, sharp arity thresholds and site representations},pdfauthor={Eren Ercan}}
\title[Equations of plane polygraphs]{Minimal equations of Haiman's plane polygraphs, sharp arity thresholds and site representations}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For the plane polygraph with $m$ sites, we determine the full minimal presentation of the defining ideal for two assigned points. Beyond the two individual assignment ideals there are exactly $\binom mj(m-3j-1)$ generators in degree $m+j$ for $0\le 3j\le m-2$. For any number of assigned points the new equations transform by the sign representation on their support. We construct minimal equations of unbounded support, compute their character by exterior powers and give the complete classification through six sites. For $r\ge2$ the first site count for a minimal $r$-slot equation invariant under permutations fixing two sites is exactly $\binom{r+1}2-1$. At equality the invariant space is one line. No hook of leg at least two occurs on the sites. We also prove the reverse moment comparison for two lower marks in trivariate diagonal harmonics for the indicated gap families.
\end{abstract}
\maketitle
\tableofcontents
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{I. Two assigned points}}\begin{center}\large\bfseries I. Two assigned points\end{center}\nopagebreak\label{partI}

\section{The equations}
Fix $m\ge1$. Allow two ordered plane points $T,S$ to take values among the ordered sites $X_1,\ldots,X_m$, with repetitions. Their reduced union of graphs is the polygraph $Z(m,2)$ of Haiman \cite{H}. Use $T$ as origin, writing $v=S-T$ and $D_i=X_i-T$. The two omitted coordinates of $T$ can always be restored by polynomial extension. Use the polynomial rings
\[
 A=\C[v_x,v_y],\qquad R=A[D_1,\ldots,D_m],\qquad \kk=(v_x,v_y).
\]
Parentheses on a vector denote the ideal of both coordinates. Put
\[
 I=\prod_i(D_i),\qquad J=\prod_i(D_i-v),\qquad
 P=\bigcap_{i,j}\big((D_i)+(D_j-v)\big),\qquad \K_m=P/(I+J).
\]
The products equal the separate intersections by independence of the differences. In particular $\K_m$ is the nilradical of $R/(I+J)$. We will also use $P,I,J$ with a subscript denoting a subset of the sites.

For linear forms $a,b$ define
\begin{equation}\label{extra}
 F(a,b)= b(v)\,\frac{\prod_i a(D_i)-\prod_i a(D_i-v)}{a(v)} .
\end{equation}
The divided difference is a polynomial, including in the coefficients of $a$. It vanishes after multiplication by $b(v)$ whenever both points choose sites. Indeed for different chosen indices the claim holds on the dense set where the denominator is nonzero, and at a common site $v=0$.

\begin{maintheorem}\label{index:maintheorem-3001}\label{gen}
The minimal generators of $P$ consist of the $2^{m+1}$ separate coordinate products in degree $m$ and the following further representations in degree $m+j$:
\begin{equation}\label{min}
 \boxed{\displaystyle
 \C\binom{[m]}{j}\ \otimes\ (\det V)^{2j+1}\otimes\Sym^{m-3j-2} V ,
 \qquad 0\le 3j\le m-2 .}
\end{equation}
Here $V$ is the space of linear forms and the first factor is the permutation module on $j$-element subsets of the sites. The separate products give two copies of $V^{\otimes m}$. Exchange of the assigned points interchanges the two copies and negates \eqref{min}, by \eqref{extra} and the quadratic factors below. In particular for $m\ge2$ the largest degree of a minimal generator is $m+\lfloor(m-2)/3\rfloor$.

For each such subset $U$ take $F$ on the remaining sites and multiply it by $\prod_{i\in U} x(D_i)x(D_i-v)$. With $a=y+zx$ and $b=x$ take the coefficients of $z^0,\ldots,z^{m-3j-2}$. These equations together with the separate products give a minimal generating set.
\end{maintheorem}

\begin{maintheorem}\label{index:maintheorem-3002}\label{ker}
Let $q,t$ record degrees in the two coordinates and set $[h]_{q,t}=\sum_{a=0}^{h-1}q^a t^{h-1-a}$. The Hilbert series of the kernel is
\begin{equation}\label{char}
 \boxed{\displaystyle
 \sum_{s=2}^m\binom ms
 \left(\frac1{(1-q)(1-t)}-1-q-t\right)^{m-s}
                \sum_{j=1}^{s-1}(qt)^j [s-j]_{q,t}.}
\end{equation}
Moreover $\K_m^2=0$, and $\Ann_A\K_m=\kk^{m-1}$. For $m\ge2$ one has the sharper containment
\begin{equation}\label{sharp}
                 \kk^{m-1}P\ \subseteq\ \kk^{m-1}(I+J).
\end{equation}
\end{maintheorem}

For $m=5$ the $68$ quintics leave five minimal sextics, one for each omitted site. For $m=8$ the numbers in degrees $8,9,10$ are $519,32,28$.
At $m=3$ the separate products miss two cubics. In degree four there is one further dimension in the kernel, obtained by multiplying those cubics by the displacement. Starting in degree four there are also the terms with $s=2$ in \eqref{char}. We give the calculation below.

\section{Linear terms at each site}
As an $A$-module split $A[D_i]$ into
\[
  A\oplus A\otimes V_i\oplus H_i ,
\]
where $V_i$ consists of the linear forms on $D_i$. For each monomial $D_i^\alpha$ of degree at least two choose one factor $D_{i,h}$ and use the generator
\[
          D_i^\alpha-D_{i,h}v^{\alpha-e_h}
\]
of $H_i$. These form a free basis by their leading monomials. They vanish at both $0$ and $v$. Thus the summands in the tensor product over $A$ indexed by the sites using $H_i$ split all three ideals. Indeed evaluation at any specified sites kills a summand using $H_i$ there and preserves the direct sum at all remaining sites. On the complement of the $H_i$ sites each separate ideal uses the product of its linear kernels. When that complement is empty, the entire summand is already in both products.

Fix $s$ sites using only $1,V_i$, temporarily omitting the other factors. Write a polynomial as a sum of tensors $f_U$ where $U\subseteq[s]$ is the set of slots in which the constant term is taken. Modulo $I$ we discard $f_\varnothing$. Let $\iota_i$ contract slot $i$ with $v$. Requiring vanishing at $D_i=0,D_j=v$ for $i\ne j$ says
\[
                  f_{U\cup\{j\}}=-\iota_j f_U
                         \quad(\varnothing\ne U,\ j\notin U).
\]
The same-site conditions require all these coefficients to vanish at $v=0$. Thus the data are
\[
   f_{\{i\}}\in\kk\otimes V^{\otimes(s-1)},\qquad
         \iota_j f_{\{i\}}=\iota_i f_{\{j\}}\quad(i\ne j),
\]
with tensor factors in their original slots. Pairwise compatibility is enough since contractions commute. The image of $J$ consists of simultaneous contractions of a single tensor in $A\otimes V^{\otimes s}$, up to an overall sign.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.8cm,>=Latex]
\node[draw=sea,fill=pale,rounded corners] (a) at (0,1) {$f$};
\node[draw=sea,fill=pale,rounded corners] (b) at (3,2) {$f_{\{i\}}$};
\node[draw=sea,fill=pale,rounded corners] (c) at (3,0) {$f_{\{j\}}$};
\node[draw=rust,rounded corners] (d) at (6,1) {$-f_{\{i,j\}}$};
\draw[->] (a) -- node[above] {$\iota_i$} (b);
\draw[->] (a) -- node[below] {$\iota_j$} (c);
\draw[->] (b) -- node[above] {$\iota_j$} (d);
\draw[->] (c) -- node[below] {$\iota_i$} (d);
\node[anchor=west,align=left,text width=5.5cm] at (7,1) {The two contractions agree on the right. Choosing the tensor on the left at once for all slots is the lifting problem.};
\end{tikzpicture}
\end{center}

Take $f_{\{i\}}$ homogeneous of degree $j\ge1$ in $v$, hence total degree $s-1+j$. On the projective line of displacements the simultaneous contraction map
\[
 V^{\otimes s}\otimes\OO(j-1)
    \longrightarrow \bigoplus_i V^{\otimes(s-1)}\otimes\OO(j)
\]
has image the compatible tuples. Locally choose one linear form with value $1$ in a trivialization of $\OO(1)$ and a second spanning the kernel. In this basis every tensor coefficient having at least one first factor is prescribed consistently by the compatible data, and the pure kernel tensor is free. The kernel line of one contraction is $\det V\otimes\OO(-1)$ by the evaluation sequence. Hence the obstruction to lifting the tuple by a polynomial tensor is precisely
\begin{align}
 (\det V)^s\otimes H^1(\PP^1,\OO(j-1-s))
       &\simeq (\det V)^j\otimes\Sym^{s-1-j}V
                       &&(1\le j\le s-1),\label{obstr}
\end{align}
and zero for larger $j$. Here $H^0(\OO(1))=V$ and the canonical bundle is $\det V\otimes\OO(-2)$. We used $H^1(\OO(j-1))=0$. Permutations of the slots act trivially on the pure kernel line. Multiplication by the displacement coordinates on \eqref{obstr} is dual to multiplication on binary forms in the opposite direction under Serre duality. In particular each piece is generated from $j=1$, and every nonzero homogeneous polynomial of degree at most $s-2$ acts nontrivially on the first piece.

Restoring the omitted free factors proves \eqref{char} and the annihilator assertion. One takes a sum over subsets, with the natural permutation of the factors $H_i$ and trivial action on the remaining obstruction. This also describes the site action. The splitting uses chosen monomials. Its character may equivalently be read on the diagonal torus, since the chosen basis is bihomogeneous.

\section{The minimal equations}
For the $s$ linear slots the first obstruction is represented by the forms $F(a,b)$ using precisely those sites, denoted $F_s(a,b)$. Indeed its single-omission data are $b(v)a^{\otimes(s-1)}$ in every slot. For independent $a,b$ and $s\ge2$ they admit no constant lift. Contracting a proposed lift in slot $i$ would force it to have $b$ in that slot and $a$ in all others, which is inconsistent for two choices of $i$. The class depends polynomially on $a,b$ with degrees $s-1,1$ and vanishes at $b=a$. It therefore factors through
\begin{equation}\label{binary}
                  (a\wedge b)\otimes a^{s-2}.
\end{equation}
For example this follows by dividing the vector of coefficients by the irreducible determinant of $a,b$. The resulting equivariant map is an isomorphism onto the first obstruction by irreducibility and \eqref{obstr}. Taking $a=x+zy$, $b=y$ gives the stated basis.

It remains to generate all contributions having one or more factors $H_i$. The following step is useful because multiplying by a single term can link the direction of the divided difference to that of a discarded site. In a set of $s+1$ active sites distinguish $i$, and let $F_s$ omit $i$. For any form $c$ we have, modulo the two separate products for the active set,
\begin{align*}
 c(D_i-v)F_{s+1}(a,b)&=a(D_i)c(D_i-v)F_s(a,b),\\
 c(D_i)F_{s+1}(a,b)&=c(D_i)a(D_i-v)F_s(a,b).
\end{align*}
These identities follow by expanding the difference of products in the two possible orders. They remain true after multiplication by factors vanishing at both positions in all previously discarded sites.

First divide $\K_m$ by $\kk\K_m$. Only $j=1$ in \eqref{obstr} remains at each active set. At the discarded sites the resulting factor is the space of polynomials in $D_i$ of degrees at least two, by retaining the top $D_i$ term of each basis vector. This identification is equivariant. More explicitly, any polynomial in $D_i$ vanishing at both $0,v$ decomposes into its $H_i$ part and a linear term with coefficients vanishing at $v=0$. The latter has the form $h(v)[D_i,v]$, where brackets denote the two by two determinant. Multiplied by a first obstruction on $s$ slots this belongs to the $s+1$ active summand in degree at least $s+2$, hence to $\kk\K_m$ by \eqref{obstr}. This argument can be applied with other discarded factors present, one at a time. It justifies using the quadratic products $\ell(D_i)\ell'(D_i-v)$ in place of the chosen lifts.

Multiplying at a discarded site gives ordinary polynomial multiplication there, by the same argument. Thus after dividing by all variables we need only degree two at each discarded site. Multiplication in an active slot gives precisely the first of the two displayed identities modulo $\kk\K_m$. It has no other component there. For a specified discarded set $U$ of size $j$, write $s=m-j$. Apart from the determinant in \eqref{binary} we must therefore take
\[
            \Sym^{s-2} V\otimes\bigotimes_{i\in U}\Sym^2 V
\]
modulo the spaces generated, for each $i\in U$, by
$a^{s-2}\otimes (ac)_i$ with arbitrary elements in the remaining factors. The incoming space here is from $s+1$ active sites. This description accounts for every multiplication by a variable, since the displacement coordinates have already been divided out.

A functional on this tensor space is a polynomial $L(a;\ell_i:i\in U)$ of degree $s-2$ in $a$ and degree two in each $\ell_i$, taking pure powers in each slot. It annihilates the incoming spaces exactly when
\begin{equation}\label{product}
                L=\prod_{i\in U}(a\wedge\ell_i)^2\,L_0(a)
\end{equation}
in a choice of determinant coordinates. Indeed for each nonzero $a$ the bilinear form in a chosen slot must have $a$ in its radical. Its quadratic is a multiple of the indicated square. This divisibility over the fraction field of $a$ descends by primitivity, and the factors are relatively prime. Conversely the product clearly suffices. This gives \eqref{min}, since $L_0$ has degree $s-2-2j$ and the factors are permuted without signs. Taking $\ell_i=x$, $a=y+zx$, $b=x$ makes every determinant factor a nonzero constant, so coefficient extraction gives the asserted basis. The separate products are independent in degree $m$, since an element multilinear in the $D_i$ alone vanishing at $D_1=v$ for a free $v$ is zero. The quotient by all variables of $\K_m$ gives the remaining generators, because $I,J$ are generated in degree $m$ and \eqref{char} starts in that degree. This proves Theorem~\ref{gen}.

\section{Products and displacement powers}
Write $F(a,b)=b(v)D(a)$ with the divided difference $D(a)$, including the chosen quadratic factors at discarded sites. Then $a(v)D(a)\in I+J$. Two such factors with independent directions $a,a'$ give zero on multiplication of their $F$ classes, since $b(v)$ is a linear combination of $a(v),a'(v)$. Polynomial dependence gives the result also for equal directions. This proves the square-zero assertion in Theorem~\ref{ker}.

For an active set of size $s$ use $h\ge1$ displacement factors on its first obstruction, including any discarded factors in the representative. Modulo $\kk^h(I+J)$ the resulting map out of
\[
       \Sym^h V\otimes \det V\otimes\Sym^{s-2} V
\]
kills all tensors with one of the $h$ factors equal to $a$ and the last factor $a^{s-2}$. This follows since $a(v)F(a,b)\in\kk(I+J)$ and the factorization in \eqref{binary} holds modulo $I+J$. In the dual, the polynomial in a variable $w$ of degree $h$ must be constant along $w+\C a$, so it contains $(a\wedge w)^h$ as a factor, again by primitivity. The quotient is consequently
\begin{equation}\label{pow}
                   (\det V)^{h+1}\otimes\Sym^{s-2-h} V,
\end{equation}
understood as zero for a negative exponent of $\Sym$. This proves \eqref{sharp}. In particular, for one displacement factor the equations to test can be taken from binary forms of degree $s-3$.

\subsection{Arbitrary sets of permitted sites}
More generally suppose the lists for $T,S$ have common part $B$ of size $m$ and disjoint private parts $U,L$ of sizes $u,l$. For $i\in U$ use variables $D_i$, and for $i\in L$ use $D_i-v$. Let $R_U,R_L$ be the two polynomial rings on these new variables over $\C$, and put $I_U=\prod_{i\in U}(D_i)$ and $J_L=\prod_{i\in L}(D_i-v)$ in the respective rings. Empty products are unit ideals.

\begin{corollary}\label{index:corollary-3001}\label{lists}
The reduced ideal and its quotient by the two separate products are
\[
 P_{\rm lists}=I_UI_B+J_LJ_B+I_UJ_L P_B,\qquad
 \frac{P_{\rm lists}}{I_UI_B+J_LJ_B}
       \simeq I_U\otimes_{\C}J_L\otimes_{\C}\K_m .
\]
For $m\ge1$ the minimal equations beyond the separate products are those of \eqref{min} tensored with $V^{\otimes(u+l)}$ and shifted up by $u+l$ degrees. The nilradical still has square zero and the same displacement annihilator. For disjoint lists the separate products suffice.
\end{corollary}
\begin{proof}
Expand in the private variables. Every coefficient must belong to $P_B$ for the two common choices. Missing an entire variable pair on the first private list imposes $J_B$ on that coefficient, since $T$ can now choose that site. Missing a pair on the second imposes $I_B$. Missing pairs on both forces the coefficient to vanish. These necessary conditions also suffice by evaluating on every assignment. They give both formulas term by term, with the evident interpretation for $B=\varnothing$. Taking the quotient by all variables in the tensor product gives the new minimal equations. The separate products remain minimal by looking at the monomials missing the opposite private factors, or, for a containment of lists, by independence of the two separate products in common degree $m$ on $B$. The assertions on the kernel follow from the tensor formula.
\end{proof}

\section{The reverse comparison in trivariate diagonal harmonics}
Here we give the argument using two assigned points.
We use the notation of \cite{D}. There are two marks $d,c$ joined by an edge and a clique on $B\sqcup M\sqcup E$, of respective sizes $m,l,r$ with $r\ge1$. The neighbours in the clique of $d,c$ are $B,A=B\cup M$, respectively. Use $d$ as root, $T=X_d$, $S=X_c$, so $v=X_c-X_d$. The nonroot labels in order are $B,E,c,M$. In the third alphabet the target is $z_Ez_M$ with $z_L=\prod_{i\in L}z_i$. The span of earlier monomials is the part of $(z_c z_M)$ in degree $r+l$. All vertex weights sum to zero and have nonzero nonempty proper subsums. Let $Q^+$ denote the cyclic plane module on this coefficient modulo earlier terms, formed with the positive third-coordinate moments and then specialized at the plane moments. The full moment coefficient is $Q$ and the harmonic operator coefficient space is $\cV$.

\begin{maintheorem}\label{index:maintheorem-3003}\label{rev}
For $m\le2$ and every gap $l$, and also for $m=3,l=1$, there are bigraded isomorphisms
\[
          Q^+\simeq Q\simeq\cV^\vee\simeq W,\qquad
 \dim W=\frac{N^m(N-1)^l k^r}{k}
                 \left(\frac{m(m+l+2)}N+\frac l{N-1}\right)
\]
where $k=m+l+r$, $N=k+2$. The character of the joint image $W$ is given by \cite[Section 3]{D}. The comparison also holds for $l=0$ for all $m$.

For $m\ge2$ and arbitrary $l$, write $\ii$ for the ideal assigning $d$ to $B$ and $c$ to $A$. Then $\kk^{m-1}\ii Q^+=0$. To prove the full comparison it suffices to test $\kk\ii Q^+=0$ on at most
\begin{equation}\label{bound}
   \sum_{0\le 3j\le m-2}\binom mj
   \left(2^l\max(m-j-2,0)-\max(m-j-2+l,0)\,\one_{m-j\ge3}\right)
\end{equation}
polynomials, with the tests for index $j$ in plane degree $m+j+l+1$. This list is independent of $r$.
\end{maintheorem}
\begin{proof}
The comparison follows from the indicated vanishing by \cite[Theorem C and Section 5]{D}. Write $J_M=\prod_{i\in M}(D_i-v)$. By Corollary~\ref{lists},
\[
                \ii=I_B+J_M P_B .
\]
The spline traces supported at $d,c$ give $\kk I_B=\kk J_A=0$ in $Q^+$. Thus the power assertion follows by \eqref{sharp}. For $m=0,1$ the separate products alone suffice, with $I_\varnothing=(1)$.

We prove $\kk P_A=0$ in $Q^+$, which also settles $l=0$.
First take the coefficient of $z_E$ with order $A,E,c$, modulo
$z_c$, with the root variable $z_d=0$. By the slot sign theorem
(Theorem~\ref{main}) it suffices, besides the separate products, to
take an alternating two-slot equation $F$ on $A$. Put
$H(T,S)=F(T,S)\lambda(S-T)$ for a linear form $\lambda$.
The plane moments allow us to replace the sum over $\{d,c\}$ in
each argument of $H$ by the negative sum over $A\cup E$, with
weights $w_i$. We claim that
\[
 2w_dw_c\,z_E H(X_d,X_c)
 =z_E\sum_{i,j\in A\cup E} w_iw_j H(X_i,X_j)=0 .
\]
Both replacements are made in the cyclic coefficient, after plane
specialization. The $A^2$ terms vanish by assignment. For one
index in $E$ and the other fixed in $A$, factor out $z_i$ at the
moving index and expand
$[u^{r-1}]\prod_{h\in E}(1+uz_h)/(1+uz_i)$.
Each resulting sum over $E$ has positive exponent and can therefore
be moved to $A$ before plane specialization. For two indices in $E$
the diagonal vanishes identically. For distinct indices factor out
$z_i z_j$ and use the coefficient of $u^{r-2}$ with both factors
removed. Both positive-power sums move to $A$ successively. This
argument needs no equality of the weights. The separate product
relations follow from the one-index argument with the other mark
excluded by a linear difference. Multiplying by $z_M$ carries
earlier terms into $(z_c z_M)$ in the required order.

Take $j$ discarded sites in $B$, with fixed quadratic factors as in Theorem~\ref{gen}, and $s=m-j$ active sites. By \eqref{pow} it suffices to test, with these quadratic factors understood, the polynomials
\[
        w(v)F_s(a,b)\prod_{i\in M} c_i(D_i-v)
\]
in the image of $(\det V)^2\otimes\Sym^{s-3}V\otimes V^{\otimes l}$, zero for $s<3$. We may use the entire first obstruction on the active set, even though some choices were redundant in Theorem~\ref{gen}. If every $c_i=a$, these tests vanish by $\kk P_A=0$. Indeed expanding the difference of the two products on the enlarged active set gives $F_s(a,b)\prod_{i\in M}a(D_i-v)$ plus a multiple of the product on the $s$ sites at $T$. With the discarded factors restored the latter is in $I_B$ before multiplication by $w(v)$. In \eqref{pow} the corresponding pure tensor is
\[
              (a\wedge w)(a\wedge b)\,a^{s-3}\otimes a^{\otimes l}.
\]
These tensors span the full symmetric power of degree $s-3+l$ apart from the determinant twist. Subtracting its dimension gives \eqref{bound}. In the asserted families this bound is zero.
\end{proof}

For $m=4,l=1$ only one test remains. In the above notation, modulo the aligned tests it is enough to take $a=x$, $b=w=y$ and the single gap form $c_i=y$. The tensor $x\otimes y$ has nonzero image in the exterior square. At $m=3,l=2$ there is also just one test, with gap forms $x,y$.

\begingroup
\let\cB\undefined
\newcommand{\cB}{\mathcal B}
\let\Tr\undefined
\newcommand{\Tr}{\operatorname{Tr}}
\let\Sym\undefined
\newcommand{\Sym}{\operatorname{Sym}}
\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\let\C\undefined
\newcommand{\C}{\mathbb C}
\let\cF\undefined
\newcommand{\cF}{\mathcal F}
\let\len\undefined
\newcommand{\len}{\ell}
\let\sgn\undefined
\newcommand{\sgn}{\operatorname{sgn}}
\let\PP\undefined
\newcommand{\PP}{\mathbb P}
\let\OO\undefined
\newcommand{\OO}{\mathcal O}
\let\cV\undefined
\newcommand{\cV}{\mathcal V}
\let\chh\undefined
\newcommand{\chh}{\operatorname{ch}}
\let\Ann\undefined
\newcommand{\Ann}{\operatorname{Ann}}
\let\one\undefined
\newcommand{\one}{\mathbf1}
\let\ii\undefined
\newcommand{\ii}{\mathcal I}
\let\cD\undefined
\newcommand{\cD}{\mathcal D}
\let\cA\undefined
\newcommand{\cA}{\mathcal A}
\let\kk\undefined
\newcommand{\kk}{\mathfrak m}
\let\VV\undefined
\newcommand{\VV}{V}
\newcommand{\Proc}{\mathcal P}
\newcommand{\Z}{\mathcal Z}
\newcommand{\HH}{\mathsf H}
\newcommand{\RG}{R\Gamma}
\newcommand{\Det}{\det V}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\gr}{\operatorname{gr}}
\par\bigskip\Needspace{10\baselineskip}
\par\bigskip\phantomsection\addcontentsline{toc}{section}{\protect\textsc{II. An arbitrary number of assigned points}}\begin{center}\large\bfseries II. An arbitrary number of assigned points\end{center}\nopagebreak\label{partII}

\section{Equations on a prescribed set of points}
Let $X_1,\ldots,X_m$ be ordered sites in the plane $L=\mathbb A^2_\C$, where $m\ge1$. For a finite set $A$ of additional points $T_i$ put
\[
 S_{m,A}=\C[X_1,\ldots,X_m,T_i:i\in A],\qquad
 J_{m,A}=\bigcap_{f:A\to[m]}\sum_{i\in A}(T_i-X_{f(i)}).
\]
Each parenthesis on a plane vector denotes the ideal of its two coordinates. The ring $R_{m,A}=S_{m,A}/J_{m,A}$ is the coordinate ring of Haiman's polygraph \cite{H}. We call the positions in $A$ slots. A site can be chosen any number of times. Write $r$ for $[r]$ in subscripts and extend ideals by the unused variables. Define
\[
 M_{m,r}=\frac{J_{m,r}}{\sum_{i=1}^r J_{m,[r]\setminus i}},\qquad
 G_{m,r}=M_{m,r}/\kk M_{m,r},
\]
where $\kk$ is the homogeneous maximal ideal of $S_{m,r}$. Thus $G_{m,r}$ records the minimal equations requiring all $r$ slots. We set $J_{m,\varnothing}=0$. Let $V$ denote plane linear forms.

\begin{maintheorem}\label{index:maintheorem-3004}\label{main}
For every $m,r\ge1$, the action of $\mathfrak S_r$ on $G_{m,r}$ is a sum of signs. Equivalently, $M_{m,r}$ is generated by alternating polynomials. Moreover $M_{m,r}=0$ for $r>m$. For any number of slots the entire ideal is generated by equations alternating in the subsets of slots on which they are written.
\end{maintheorem}

For one slot the equations are the products of one coordinate difference from each site, since the differences are independent variables. For two slots the first additional equation is the determinant $[T_1-X_1,T_2-X_1]$ at $m=2$. A calculation for all $m$ in two slots gives the representations in Theorem~\ref{gen}. The next case already requires three slots at five sites. The construction below works without a bound on the number of slots.

\begin{maintheorem}\label{index:maintheorem-3005}\label{unbounded}
Let $r\ge2$ and put $b=m+1-\binom{r+1}{2}$. If $b\ge0$, the minimal equations requiring $r$ slots contain a site-invariant copy of
\begin{equation}\label{copy}
   \boxed{\displaystyle\sgn_r\otimes (\Det)^{\binom r2}\otimes\Sym^b V}
   \qquad\text{in degree }m+\binom{r-1}{2}.
\end{equation}
In particular $G_{m,r}\ne0$ for every such pair.
\end{maintheorem}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Input & Conclusion & Proof\\\midrule
Two slots with other assignments & Vanishing for the exterior square of the universal ideal & Theorem~\ref{van}\\
Arbitrary $m,b$ & Sign on each new set of slots and a bound on its size & Section~\ref{proofmain}\\
Minimal equations & Character via the nested scheme or finite evaluation matrices & Theorem~\ref{formula}\\
Prescribed $r$ & A family detected by an $r$-dimensional socle & Section~\ref{family}\\
At most five sites & Complete list of generators for any number of slots & Theorem~\ref{five}\\
\bottomrule
\end{tabularx}
\end{center}
The sign has a geometric origin. After identifying two point variables, the obstruction to alternation is the first cohomology of an exterior square. Its sections have an independent description by retaining the assignments for which two site indices agree. The freeness theorem for a special arrangement of Haiman then rules out the obstruction even over the locus where all the sites coalesce.

\begin{research}\label{index:research-3001}
Does the full multigraded space of first syzygies admit a description by nested Hilbert schemes that is compatible with forgetting an assigned point?
\end{research}

\section{The universal ideal and the complex of assignments}
Let $\HH_m=\operatorname{Hilb}^m(L)$, $\Z\subset\HH_m\times L$ its universal family, $\ii$ the ideal of $\Z$, $\cB$ the tautological algebra and $\Proc$ the Procesi algebra, the direct image of the structure sheaf of the isospectral Hilbert scheme. Write $F_t=\Proc\otimes\cB^{\otimes t}$ and suppress pullbacks of bundles. We use Haiman's theorem \cite[Theorem 2.1]{H2}
\begin{equation}\label{haiman}
             \RG(\HH_m,F_t)=R_{m,t}[0].
\end{equation}
The isomorphism evaluates the ordered site variables on the isospectral scheme and the $t$ point variables in the respective tautological factors. In particular it respects unit insertions and multiplication by coordinates.

Keep $t$ other slots fixed throughout, with label set $D$. Give $r$ more plane variables $Y_1,\ldots,Y_r$ independent coordinates. Let $\ii_i$ be the ideal pulled back in position $i$. Set
\[
 C_{t,r}=\RG\left(\HH_m\times L^r,F_t\otimes
                       \bigotimes_{i=1}^r{}^{\mathbf L}\ii_i\right).
\]
The symmetric group acts with the usual signs on complexes. A variable of $D$ always records an assignment, even when some of the $Y_i$ are free.
\begin{lemma}\label{index:lemma-3001}\label{cube}
There is no cohomology above $r-1$, and
\[
 H^{r-1}(C_{t,r})=
 \sgn_r\otimes
 \frac{J_{m,D\sqcup[r]}}{\sum_{i=1}^r J_{m,D\sqcup([r]\setminus i)}} .
\]
On identifying any of the $Y_i$ with one another by derived restriction, this top group is its ordinary quotient by the corresponding differences.
\end{lemma}
\begin{proof}
Use $[\OO\to\OO_{\Z}]$ in degrees zero and one for each ideal. The factors use independent plane variables and $\Z$ is flat over $\HH_m$. Consequently the tensor products at the vertices are ordinary products over the base. By \eqref{haiman} the vertex at $A\subseteq[r]$ has sections
\[
           R_{m,D\sqcup A}[Y_i:i\notin A]
\]
and no higher cohomology. The arrows are the quotient maps with the incidence signs of the cube. Map the constant cube with entry $S_{m,D\sqcup[r]}$ onto this one. The constant cube is acyclic for $r\ge1$ and its kernel has entries the indicated ideals. Its last cokernel gives the formula, including the orientation sign at the last vertex. The difference equations on $L^r$ have a finite free Koszul resolution. Tensoring with it commutes with derived sections, and the top cohomology of the tensor is the ordinary quotient because there is no higher group.
\end{proof}

\section{Vanishing for the exterior square}\label{ext}
In $R=R_{m,t+2}$ distinguish the first two slots. Let $R^{\ne}$ be the ring of the reduced union of graphs using \emph{different indices} in these positions. Their geometric values may coincide. Put $K=\ker(R\to R^{\ne})$, with $R^{\ne}=0$ for $m=1$.
\begin{maintheorem}\label{index:maintheorem-3006}\label{van}
For all $m\ge1$, $t\ge0$, the derived exterior square of $\ii$ agrees with its ordinary exterior square, and
\begin{equation}\label{vanishing}
       \RG(\HH_m\times L,F_t\otimes\textstyle\bigwedge^2\ii)
                   \simeq (\Det)\otimes K[0].
\end{equation}
The two slot variables act on the right through their common value. In particular the bidegree shift in \eqref{vanishing} is $(1,1)$.
\end{maintheorem}

\subsection{The map to two tautological factors}
The family is finite flat over the smooth $\HH_m$, hence Cohen--Macaulay of codimension two in the smooth product. Locally $\ii$ has a free resolution $[U\to W]$ of length one. The exterior square is represented by
\[
        \Sym^2 U\longrightarrow U\otimes W\longrightarrow\bigwedge^2 W .
\]
It is acyclic away from $\Z$ since the ideal there is a line bundle. The first arrow is injective by torsion freeness. Its cokernel has projective dimension at most one and hence no associated prime of height at least two. This rules out homology in the middle. Write $\cD=\bigwedge^2\ii$. It has projective dimension at most two and support in $\Z$.

Let $\pi:\HH_m\times L\to\HH_m$ be projection. There is a natural inclusion
\begin{equation}\label{incl}
           \pi_*\cD\lhook\joinrel\longrightarrow
                      (\Det)\otimes\cB^{\otimes2}.
\end{equation}
Indeed take the alternating summand of two copies of $[\OO\to\OO_\Z]$ after derived restriction to the diagonal of the two planes. The constant term disappears, the middle term is $\OO_\Z[-1]$, and the last term, a subcomplex, is
\[
          (\OO_\Z\otimes^{\mathbf L}\OO_\Z)^{+}[-2].
\]
Here $+$ occurs because the two factors originally had odd degree. Thus degree zero comes from the symmetric part of the second Tor. On pushing to $\HH_m$ this Tor is the top kernel of the Koszul complex of the two coordinate differences on $\cB^{\otimes2}$. Each Koszul generator changes sign on exchange, so their exterior product is fixed. The top kernel gives \eqref{incl} after taking invariants. This also explains why the map exists before taking sections.

Tensor by $F_t$ and take sections. By \eqref{haiman} the answer is the symmetric part of the simultaneous kernel of the two differences on $R$, with the stated twist. On a component with different indices at least one difference is a nonzero polynomial. On a component with equal indices the differences vanish and exchange acts trivially. Restriction to all components is injective. The kernel is therefore precisely $K$ and is already symmetric. By Lemma~\ref{cube} with $r=2$, the only possible higher group is $H^1$.

\subsection{Where the first cohomology can live}
Use $\Sigma$ for the small diagonal in the ordered site space, or its image in the affine space of cycles $\Sym^m L$. The two definitions give the same support condition on modules over the ordered site ring, by finiteness. Write
\[
           C=\RG(\HH_m\times L,F_t\otimes\cD),\qquad H=H^1(C).
\]
We argue by induction on $m$, simultaneously for all $t$. At $m=1$ the scheme is affine. For $m=2$ translate the first site to zero, and let $v$ be the second. The ideal with any number of slots is generated by
\[
        T_{i,a}(T_{i,b}-v_b),\qquad [v,T_i],\qquad [T_i,T_j]
                  \qquad(a,b\in\{1,2\}).
\]
Indeed the products reduce to terms multilinear on a subset of slots, and the brackets interchange coordinate choices among the slots and the factors of $v$. For fixed slot subset and bidegree this leaves at most one monomial. Evaluation at $T_i=\epsilon_i v$ separates these terms by the independent squarefree functions of $\epsilon_i\in\{0,1\}$. Modulo equations missing either distinguished slot only their mutual bracket is needed. After identifying these slots in the module of Lemma~\ref{cube}, exchange acts trivially, because the orientation sign cancels the bracket sign and every multiplier is fixed. Its alternating summand $H$ vanishes.

Suppose $m\ge3$. Off $\Sigma$, split a cycle into disjoint nonempty parts. Locally for the \'etale topology on the cycle space one may order these parts and vary them with disjoint supports. Over this cover the Hilbert scheme is the corresponding open part of a product of smaller Hilbert schemes, by taking the disjoint union of finite schemes. The tautological algebra is the sum of the tautological algebras of the parts. The isospectral scheme is the disjoint union over allocations of the ordered indices of the products of the smaller isospectral schemes. Indeed these products are reduced, and taking the reduced ordered fibre product with the cycle map commutes with the \'etale restriction. This gives the corresponding direct sum decomposition of $\Proc$.

The support of $\cD$ splits according to the part containing the plane point. Near that part the other universal ideals are units, so $\cD$ is pulled back from the one smaller family there. After expanding the tensor power of the tautological algebra, the induction hypothesis applies on this factor and \eqref{haiman} on the others. The product formula and flat base change give vanishing in positive degrees over this open set. Thus $H$ is supported on $\Sigma$.

\subsection{Exclusion of the small diagonal}
The preimage of $\Sigma$ on the support of $\cD$ has dimension at most $2+(m-1)$, by the dimension of the punctual Hilbert scheme \cite[Section 3]{H}. The common point varies in two dimensions and the extra point must coincide with it. In the smooth product of dimension $2m+2$ this gives codimension at least $m+1$. Since $F_t\otimes\cD$ has a locally free resolution of length at most two, local cohomology there begins in degree at least $m-1$. This follows by applying local cohomology to the resolution, using the codimension bound for its locally free terms. Computing with a \v Cech complex of equations for $\Sigma$ on the affine cycle space, pulled back to the product, gives
\begin{equation}\label{depth}
                    H^i_\Sigma(C)=0\qquad(i<m-1).
\end{equation}

We also have $H^1_\Sigma(R^{\ne})=0$. Indeed write $X_i=(x_i,y_i)$. The ring $R^{\ne}$ is free over $\C[y_1,\ldots,y_m]$. To see the precise restriction used here, place the distinguished slots first. Set the first coordinate of slot two equal to zero. This gives the special arrangement $Z'(m,2)$ in \cite[Definition 4.9.1]{H}, with the site index of slot two excluded from the indices of the preceding slots. The subsequent slots are unrestricted. Its freeness follows from \cite[Lemma 4.9.6 and Theorem 4]{H}, using the common ideal basis for the arrangement with slot two omitted. Simultaneous translation in the first coordinate restores a polynomial variable. Now $y_i-y_1$ for $2\le i\le m$ form a regular sequence in the ideal of $\Sigma$, of length $m-1\ge2$.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small,box/.style={inner sep=5pt,rounded corners=2pt,fill=pale,text=sea}]
\node (a) at (0,0) {$H^1_\Sigma(C)=0$};
\node[box] (b) at (3,0) {$H$};
\node[box] (c) at (6.55,0) {$H^2_\Sigma((\Det)\otimes K)$};
\node (d) at (11,0) {$H^2_\Sigma(C)$};
\node (e) at (6.55,-1.55) {$H^2_\Sigma((\Det)\otimes R)$};
\node (f) at (1.7,-1.55) {$H^1_\Sigma((\Det)\otimes R^{\ne})=0$};
\draw[->] (a)--(b);
\draw[->] (b)--node[above,font=\scriptsize]{boundary}(c);
\draw[->] (c)--(d);
\draw[->,color=sea,thick] (c)--node[left,font=\scriptsize]{injective}(e);
\draw[->] (d) |- (e);
\draw[->] (f.north east) -- (c.south west);
\end{tikzpicture}

\small The top row is exact. The map down factors through the last term of the row.
\end{center}
Indeed, apply local cohomology to the truncation triangle
\[
    (\Det)\otimes K\ \longrightarrow C\ \longrightarrow H[-1]\ \longrightarrow .
\]
Since $H$ is supported on $\Sigma$, \eqref{depth} makes the boundary injective. On the other hand, composing the next arrow with the map induced by \eqref{incl} gives the inclusion on local cohomology induced by $K\subset R$, using \eqref{haiman}. This is injective by the preceding vanishing for $R^{\ne}$. The image of the boundary is therefore zero. This proves Theorem~\ref{van}, including the borderline case $m=3$.

\section{Signs and the number of slots}\label{proofmain}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix two slots and regard all others as the $t$ existing assignments of Lemma~\ref{cube}. After identifying the two plane variables, the alternating summand of the top cohomology is zero by Theorem~\ref{van}. The orientation in the lemma shows that the transposition acts by minus one on the corresponding quotient of the ideal. Passing to $G_{m,r}$ imposes the missing-slot relations for the other positions and sets all variables to zero, so the conclusion passes to this quotient. This works for every transposition. Homogeneous lifts of generators can be alternated by averaging, and graded Nakayama proves generation. Induction on the number of slots gives the assertion for $J$.

For the bound, the derived tensor in Lemma~\ref{cube} is in nonpositive degrees. The map $\HH_m\times L^r\to\Sym^m L\times L^r$ is projective with fibres of dimension at most $m-1$, by the same punctual dimension formula applied to the distinct support points. Since the target is affine, cohomology vanishes above $m-1$. Taking $t=0$ gives $M_{m,r}=0$ for $r>m$.
\end{proof}

One can already conclude that the full ideal in any number of slots is determined by a finite list at fixed $m$. We next describe the multiplicities including the $\mathfrak S_m$ action and both plane degrees.
\section{The character of the minimal equations}\label{char2}
Put $A=\C[X_1,\ldots,X_m]$, $B=\C[x,y]$. Define
\[
 K_s=\ker\left(A\otimes\bigwedge^s B\longrightarrow
                   \bigoplus_{\substack{I\subseteq[m]\\|I|=s}} A\right),
 \qquad
 f_1\wedge\cdots\wedge f_s\longmapsto
                 \left(\det(f_j(X_i))_{i\in I,j\in[s]}\right)_I .
\]
The rows are in increasing order and $K_0=0$. Identify a wedge with its determinant on the slots. Denote by $B_s^+=(B^{\otimes s})^{\mathfrak S_s}_{>0}$ the positive-degree invariant polynomials on them. For a second description let $N_m=\operatorname{Hilb}^{m,m+1}(L)$ and $p:N_m\to\HH_m\times L$ record the smaller scheme and the residual point $Y$. The quotient of its ideal by the larger scheme's ideal defines a line bundle $\mathcal L$ on $N_m$.
\begin{maintheorem}\label{index:maintheorem-3007}\label{formula}
Let $E_{m,r}=\operatorname{Hom}_{\mathfrak S_r}(\sgn_r,G_{m,r})$. As $\mathfrak S_m\times GL(V)$ representations,
\begin{align}
 E_{m,r}&\simeq K_r\big/\left(K_{r-1}\wedge B+A_{>0}K_r+B_r^+K_r\right),\label{exterior}\\
 &\simeq
 \frac{H^{r-1}(N_m,p^*\Proc\otimes\mathcal L^r)}
      {(X_1,\ldots,X_m,Y)H^{r-1}(N_m,p^*\Proc\otimes\mathcal L^r)}.\label{nested}
\end{align}
For $r\ge2$ it suffices in \eqref{exterior} to use bidegrees $(a,b)$ with $a,b\le r(m-1)$ and $a+b\ge m$. For $r=1$ the answer is $V^{\otimes m}$ with its permutation action. For $s$ available slots the full module of minimal generators is isomorphic to
\begin{equation}\label{induction}
 \bigoplus_{r=1}^{\min(m,s)}
 E_{m,r}\otimes\operatorname{Ind}^{\mathfrak S_s}_{\mathfrak S_r\times\mathfrak S_{s-r}}
                  (\sgn_r\boxtimes\one).
\end{equation}
\end{maintheorem}

\begin{proof}
The alternating part of $J_{m,r}$ is $K_r$, since every repeated row gives zero. Alternating the missing-slot ideals gives exactly $K_{r-1}\wedge B$, by first alternating on the other $r-1$ slots. Modulo these ideals, choose alternating homogeneous generators by Theorem~\ref{main}. Projecting a product of such a generator and a positive-degree polynomial to sign replaces the multiplier by its average. The positive invariants are generated as an ideal in the invariants by positive site and positive slot polynomials. This proves \eqref{exterior}.

For \eqref{nested}, first set all $r$ slot variables equal to $Y$ in $M_{m,r}$. The quotient is generated by signs over a ring fixed by $\mathfrak S_r$. After the orientation twist, only the trivial representation remains in top cohomology. Lemma~\ref{cube} therefore identifies the sign multiplicity of this quotient with
\[
 H^{r-1}\left(\HH_m\times L,\Proc\otimes\mathbf L\Sym^r\ii\right).
\]
Here and below cohomology of a complex means hypercohomology. We detail why $\mathbf L\Sym^r\ii=Rp_*\mathcal L^r$. The projectivization of one-dimensional quotients of $\ii$ parametrizes the nested pair, by taking the kernel of the quotient at the indicated point. Locally in a presentation $U\to W$ of ranks $h,h+1$ this is the zero scheme in $\PP(W)$ of the map from $U$ to $\OO(1)$. Its reduced support is irreducible of dimension $2m+2$ by \cite[Proposition 3.5.2]{H}. Thus the $h$ equations are regular. The scheme is generically reduced where the residual point is disjoint from the smaller scheme, so it is reduced. The Koszul resolution twisted by $\OO(r)$ has twists $r-h,\ldots,r$. On the projective $h$-space fibres all negative twists on this list are acyclic, and nonnegative ones have only sections. Pushing down gives the complex with terms $\bigwedge^j U\otimes\Sym^{r-j}W$ in degrees $-j$, precisely the derived symmetric power. The comparison is the canonical map from the universal quotient, so it glues. Taking the remaining quotient by the site and $Y$ variables yields \eqref{nested}.

For the upper degree bound, $R_{m,r}$ is free over the site $y$ coordinates by \cite[Theorem 4]{H}. Hence $J_{m,r}/(y_1,\ldots,y_m)J_{m,r}$ injects into the specialized polynomial ring. Each $y(T_i)^m$ belongs to the specialized one-slot ideal by the monic product over the sites. Every monomial of $y$ degree greater than $r(m-1)$ is therefore in the image of a proper subset ideal if $r\ge2$. Interchange the coordinates for the other bound. The lower bound follows from Lemma~\ref{low} below.

Finally filter $J_{m,s}/\kk J_{m,s}$ by the number of slots needed for a representative, taking spans. The graded piece on $r$ slots is the direct sum of the respective $G_{m,r}$ over all $r$-subsets. Indeed, to detect the summand on a given subset, set every other slot to $X_1$ and pass to $G_{m,r}$. This preserves the ideal and its multiples by the maximal ideal, and kills the contribution of every other subset of size at most $r$. The maps into the associated graded are canonical and equivariant, even though this test chose one site. Complete reducibility gives \eqref{induction}.
\end{proof}

In particular the first formula can be used with only finite vector spaces. In each bidegree use monomial wedges and site monomials, evaluate their determinants by polynomial expansion, and take the kernel. Subtract the span of the wedge products and multiples in \eqref{exterior}, using orbit sums of monomials for the slot invariants. This yields the weight spaces with their site actions. Two adjacent weight multiplicities give the multiplicity of any prescribed two-row Schur functor by subtraction.

\section{Equations requiring arbitrarily many slots}\label{family}
\begin{lemma}\label{index:lemma-3002}\label{low}
Every nonzero element of $J_{m,s}$ homogeneous of total degree $d$ has $d\ge m$.
\end{lemma}
\begin{proof}
Translate one site to zero and take coefficients in its original coordinates. It suffices to exclude equations of degree less than $m$ in the translated variables. Setting any slot to zero preserves the assignment condition. By inclusion and exclusion isolate a nonzero part whose monomials use exactly the same $a$ slots, each positively. Necessarily $a>0$.

Among the site monomials with nonzero polynomial coefficient in these slots choose one using as many different sites as possible, say $k$. If $d<m$ then $k\le d-a\le m-1-a$. Assign the slots to distinct nonzero sites outside the chosen support. When extracting the chosen monomial in its $k$ sites after this substitution, its coefficient comes only from that monomial, since any further site in the original term would contradict maximality. The coefficient stays nonzero because the $a$ substituted points are independent. This contradicts the assignment condition.
\end{proof}

The following test separates an alternating equation from all lower equations at once. Let $C$ be a punctual quotient of $B=\C[x,y]$ at the origin of length $m+1$. Write $S=\{f\in C:xf=yf=0\}$ for its socle. Assume $\dim S=r$. Evaluate a wedge at zero sites, then reduce each factor modulo the ideal of $C$.
\begin{lemma}\label{index:lemma-3003}\label{socle}
This operation on $K_r$ takes values in $\bigwedge^r S$ and induces a map $E_{m,r}\to\bigwedge^r S$. For $j<r$ it vanishes on $K_j$ whenever $j\ge1$.
\end{lemma}
\begin{proof}
A line $D\subset S$ is an ideal. The quotient $C/D$ has length $m$ with support at zero. For $F\in K_j$, its reduction at zero sites in $\bigwedge^j(C/D)$ is zero. Indeed on the isospectral Hilbert scheme of length $m$ the polynomial wedge defines a section of the pullback of $\bigwedge^j\cB$. This section vanishes at distinct sites by the defining determinants of $K_j$. It therefore vanishes everywhere, since that open set is dense and the scheme is reduced. Apply this at the point corresponding to $C/D$ with all sites zero.

Consequently the value in $\bigwedge^j C$ belongs to $D\wedge\bigwedge^{j-1}C$ for every such line. Already the $r$ coordinate lines of a basis of $S$ force a surviving wedge to contain all $r$ vectors. This proves the vanishing for $j<r$ and the image assertion for $j=r$. In \eqref{exterior} the missing-slot terms now vanish, as do the site multiples. Every positive-degree slot monomial kills $S^{\otimes r}$ because its factors are socle elements. Thus the positive invariant multiples vanish too.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{unbounded}]
Write $T_i=(u_i,v_i)$ and $P(Z)=\prod_{j=1}^m(Z-x_j)$. Consider
\begin{equation}\label{familyeq}
    F_r=\prod_{1\le i<j\le r}(v_j-v_i)\ P[u_1,\ldots,u_r],
\end{equation}
where the last factor is the divided difference of order $r-1$. It is symmetric and polynomial in its arguments. At repeated site indices the Vandermonde vanishes. At distinct indices the divided difference is zero by interpolation on the dense set of distinct first coordinates. Thus $F_r\in J_{m,r}$ and its degree is $m+\binom{r-1}{2}$.

Take the monomial quotient $C$ whose standard monomials in the rows of $y$ degrees $0,\ldots,r-1$ have respective lengths
\[
                     r+b,\quad r-1,\quad r-2,\quad\ldots,\quad 1 .
\]
These sum to $m+1$. The last monomial in each row gives a basis vector of its socle. At zero sites the divided difference in \eqref{familyeq} becomes the complete homogeneous symmetric function $h_{m-r+1}(u_1,\ldots,u_r)$. In each term of the Vandermonde the $r$ assigned $v$ exponents use the rows once each. The maximum total $u$ degree that can survive is the sum of their lengths minus $r$, precisely $m-r+1$. Hence only the last monomial of each row survives. All their coefficients in the complete function are one. The value of $F_r$ is the nonzero wedge
\begin{equation}\label{survivor}
      x^{r+b-1}\wedge\bigwedge_{j=1}^{r-1} x^{r-1-j}y^j,
\end{equation}
where the wedge is ordered by increasing second degree. By Lemma~\ref{socle} this proves minimality.

The class is invariant in the sites. It has weight $(m-r+1,\binom r2)$. Under $y\mapsto y+\lambda x$ the divided difference stays fixed. Every nonconstant term from the Vandermonde expansion replaces some $v_j-v_i$ by $u_j-u_i$. Use
\[
 (u_j-u_i)P[u_1,\ldots,u_r]
     =P[u_1,\ldots,\widehat{u_i},\ldots,u_r]
        -P[u_1,\ldots,\widehat{u_j},\ldots,u_r].
\]
To retain the Vandermondes after deleting either index it suffices to differentiate at $\lambda=0$. Then every other factor is unchanged, so each resulting term belongs to the ideal missing $i$ or the ideal missing $j$. Thus the raising operator kills the class. This is the highest weight in \eqref{copy}, proving the theorem.
\end{proof}

\begin{center}
\begin{tikzpicture}[scale=.54,font=\small]
\foreach \j/\w in {0/6,1/3,2/2,3/1}{
\foreach \i in {1,...,\w}{\draw[sea!70,fill=pale] (\i-1,\j) rectangle (\i,\j+1);}
\fill[rust] (\w-1,\j) rectangle (\w,\j+1);
}
\node[above] at (3,4.25) {$m=11,\quad r=4,\quad b=2$};
\draw[->,thick,sea] (7,2)--(9.3,2);
\node[anchor=west] at (10,2) {$x^5\wedge x^2 y\wedge xy^2\wedge y^3$};
\node[anchor=west,text=rust] at (10,0.7) {Socle of a length-twelve quotient};
\end{tikzpicture}
\end{center}

For $r=3,m=5$ the surviving wedge is $x^2\wedge xy\wedge y^2$. As a determinant this is the product of the three brackets of the slots. Thus a sextic is already indispensable. For $r=4$ one obtains a minimal equation of degree twelve at nine sites, and for $r=5$ one of degree twenty at fourteen sites. In particular the maximum number of slots needed at $m$ sites is at least $\lfloor(\sqrt{8m+9}-1)/2\rfloor$.

\section{All numbers of slots through five sites}\label{small}
\begin{maintheorem}\label{index:maintheorem-3008}\label{five}
For $m\le4$, every equation follows from those on one or two slots. For $m=5$ the only further minimal equations are the sextic \eqref{familyeq} on each triple of slots. Thus the least site count requiring three slots is five. For any $s$ slots at five sites there are
\[
          32s+4\binom{s}{2}\quad\text{minimal quintics},\qquad
          5\binom{s}{2}+\binom{s}{3}\quad\text{minimal sextics}
\]
and no other degrees.
\end{maintheorem}
The proof uses finite certificates. We explain why a calculation with one coordinate of the sites set to zero suffices for all degrees in characteristic zero.

\begin{proof}
Theorem~\ref{main} reduces the problem to at most $m$ slots. The one- and two-slot lists are known by Theorem~\ref{gen}. For clarity we specify the polynomials used here. Translate site one to zero. Take the $2^m$ separate coordinate products at each slot. On a pair take the coefficients of $z^j$, $0\le j\le m-2$, in \eqref{familyeq} for $r=2$ with $x$ replaced throughout by $x+zy$. At $m=5$ omit one site $i$ in turn, use the pair equation with $x,y$ interchanged on the other four sites, and multiply by the two first-coordinate differences to $X_i$. At five sites add \eqref{familyeq} on each triple. All these polynomials vanish on assignments. Let $I$ denote their ideal.

\subsection*{The specialization test}
Fix the number $s$ of slots. For each $y$ degree the proposed quotient by $I$ is a finite graded module over the site $x$ ring, by the monic one-slot equations. On passing to its fraction field, the slot $x$ coordinates split into the $m$ distinct choices at each slot. At each such choice the one-slot product using the $y$ factor at the chosen site and $x$ factors elsewhere forces the correct second coordinate. This gives $m^s$ copies of the polynomial ring in the $m-1$ remaining site $y$ coordinates. Consequently an upper bound
\[
         \operatorname{Hilb}_t\big(S/(I,x_1,\ldots,x_m)\big)
                         \le_{\rm coeff} \frac{m^s}{(1-t)^{m-1}},
\]
where $S$ here has the translation removed and only $y$ degree is recorded, proves $I=J$. Indeed in each $y$ degree graded Nakayama gives a surjection of a free module of the generic rank onto the proposed quotient. Its kernel has rank zero and must vanish. Thus the quotient has no site $x$ torsion and its generic identification with the assignment ring suffices.

After specialization, work modulo $1\,000\,003$. An upper bound on the dimensions here is valid in characteristic zero by reduction of the integer relation matrices in each bidegree. Only finitely many $x$ degrees survive because each slot $x$ has $m$th power zero. Use graded reverse lexicographic order, with the variables in the order slot $y$, site $y$, slot $x$ and with indices increasing in each list. The following numbers give the certificates.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Sites & Slots & Leading monomials & Numerator after multiplying by $(1-t)^{m-1}$\\
\midrule
3 & 3 & 40 & 27\\
4 & 4 & 262 & 256\\
5 & 4 & 1155 & 625\\
\bottomrule
\end{tabular}
\end{center}
The counts are reproducible by \texttt{verify.py}. First reduce each input against its predecessors, keeping each nonzero remainder with leading coefficient one. For each pair of indices in the corresponding \texttt{pairs} file, subtract the two monomial multiples at the least common multiple of their leading monomials, and reduce and append as before. Use a shortest available reducer, with ties going to the earliest. This produces elements of the specialized ideal. The listed leading monomials alone suffice for the upper bound. To count their standard monomials, split the exponents of one variable into intervals at the exponents in the list. On each interval retain the generators with exponent at most the lower endpoint and remove that variable. Recurse and multiply by the geometric sum on the interval. Slot exponents are bounded and the site variables contribute denominators $1-t$. The resulting numerators are in the table.

Specializing unused slots to the translated origin gives the results with fewer slots. In doing so a generator using an omitted slot restricts to an equation in at most two positions, already covered by the one- and two-slot list.

\subsection*{Five slots at five sites}
It remains to test $G_{5,5}$. By Theorem~\ref{main} take alternating representatives and project to the part positive in each slot by the commuting differences from evaluation at the origin. This changes a representative only by missing-slot equations. Every alternating polynomial positive in these five slots belongs to the ideal of assignments, even with arbitrary site coefficients. Indeed one must either choose the origin or repeat one of the other four sites. Thus one may discard all positive site coefficients in this part on taking minimal generators.

At zero sites the one-slot products remove all individual monomials of degree at least five. To see this within the preceding projection, subtract their multiples before specializing, project to positive support and alternate. Any remaining alternating polynomial on positive support with zero constant site coefficient belongs to the site multiples by the preceding observation. It therefore suffices to span
\[
                  \bigwedge^5\left(\bigoplus_{j=1}^4\Sym^j V\right)
\]
by projected multiples of the lower equations. Its dimension is $\binom{14}{5}=2002$. In \texttt{wedge.py}, multiply each degree-five pair and the triple sextic at zero sites by monomials of degrees zero to four separately in their own positions. Discard terms outside the indicated degrees, replace tensor products by wedges and wedge with all complementary monomial lists up to five positions. The resulting integer vectors have rank $2002$ modulo the same prime, proving spanning over $\C$. This proves the last case. The counts follow from \eqref{induction}, Theorem~\ref{unbounded} and the two-slot formula.
\end{proof}

\begin{research}\label{index:research-3002}
Is $m=\binom{r+1}{2}-1$ the least number of sites for which $G_{m,r}\ne0$ for $r\ge4$?
\end{research}

\par\endgroup
\par

\par\bigskip\Needspace{6\baselineskip}\phantomsection\addcontentsline{toc}{section}{\protect\textsc{III. The first site count and the ideal on six sites}}\begin{center}\large\bfseries III. The first site count and the ideal on six sites\end{center}\nopagebreak\label{partIII}
\begingroup
\let\cB\undefined
\newcommand{\cB}{\mathcal B}
\let\Tr\undefined
\newcommand{\Tr}{\operatorname{Tr}}
\let\Sym\undefined
\newcommand{\Sym}{\operatorname{Sym}}
\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\let\C\undefined
\newcommand{\C}{\mathbb C}
\let\cF\undefined
\newcommand{\cF}{\mathcal F}
\let\len\undefined
\newcommand{\len}{\ell}
\let\sgn\undefined
\newcommand{\sgn}{\operatorname{sgn}}
\let\PP\undefined
\newcommand{\PP}{\mathbb P}
\let\OO\undefined
\newcommand{\OO}{\mathcal O}
\let\cV\undefined
\newcommand{\cV}{\mathcal V}
\let\chh\undefined
\newcommand{\chh}{\operatorname{ch}}
\let\Ann\undefined
\newcommand{\Ann}{\operatorname{Ann}}
\let\one\undefined
\newcommand{\one}{\mathbf1}
\let\ii\undefined
\newcommand{\ii}{\mathcal I}
\let\cD\undefined
\newcommand{\cD}{\mathcal D}
\let\cA\undefined
\newcommand{\cA}{\mathcal A}
\let\kk\undefined
\newcommand{\kk}{\mathfrak m}
\let\VV\undefined
\newcommand{\VV}{V}
\let\Proc\undefined
\newcommand{\Proc}{\mathcal P}
\let\Z\undefined
\newcommand{\Z}{\mathcal Z}
\let\HH\undefined
\newcommand{\HH}{\mathsf H}
\let\RG\undefined
\newcommand{\RG}{R\Gamma}
\let\Det\undefined
\newcommand{\Det}{\det V}
\let\Alt\undefined
\newcommand{\Alt}{\operatorname{Alt}}
\let\gr\undefined
\newcommand{\gr}{\operatorname{gr}}

\section{The first occurrence of an equation}
Work over $\C$. Let $X_1,\dots,X_m$ be ordered sites in the plane and let $T_1,\dots,T_r$ be further plane points, called slots. In the polynomial ring on all their coordinates put
\[
 J_{m,r}=\bigcap_{\sigma:[r]\to[m]}\sum_i (T_i-X_{\sigma(i)}),
 \qquad M_{m,r}=J_{m,r}\Big/\sum_i J_{m,[r]\setminus i},\qquad
 G_{m,r}=M_{m,r}/\mathfrak n M_{m,r}.
\]
The ideal of a vector uses both coordinates. We extend the ideals on smaller sets of slots and write $\mathfrak n$ for the homogeneous maximal ideal. The empty set of slots gives the zero ideal. Thus $G_{m,r}$ counts minimal equations which require the indicated $r$ slots. The two symmetric groups permute sites and slots separately. Write $V$ for plane linear forms and $c_j=\binom{j+1}2$.

\begin{maintheorem}\label{index:maintheorem-800001}\label{ar:first}
For $r\ge2$ and $m\ge1$, with $\mathfrak S_{m-1}$ fixing one site,
\[
 \boxed{\quad G_{m,r}^{\mathfrak S_{m-1}}\ne0
       \quad\Longleftrightarrow\quad G_{m,r}^{\mathfrak S_m}\ne0
       \quad\Longleftrightarrow\quad m\ge c_r-1.\quad}
\]
At $m=c_r-1$ both spaces are the same line, of type
$\sgn_r\otimes(\det V)^{c_{r-1}}$ in degree $r(r-1)$. In particular the standard representation of the sites is absent through this value.
\end{maintheorem}
More generally, for $m\ge c_r-1$ the first degree of either fixed space is $m+\binom{r-1}2$. There the two spaces coincide and are exactly
\[
                \sgn_r\otimes(\det V)^{c_{r-1}}\Sym^{m+1-c_r}V .
\]
The statement about the standard representation follows by inducing the trivial representation of $\mathfrak S_{m-1}$. Site symmetry matters even for two slots. At five sites the new sextics form the permutation representation on the sites Theorem~\ref{gen}.

\begin{maintheorem}\label{index:maintheorem-800002}\label{ar:sign}
For $r\ge2$, $G_{m,r}$ has no copy of the site sign. For $m\ge3$ every equation follows from equations on at most $m-1$ slots.
\end{maintheorem}

For the degree bound let $s_r$ be the least sum of the degrees of $r$ distinct nonconstant plane monomials. Thus we take two of degree one, three of degree two and so on until $r$ monomials have been taken.
\begin{maintheorem}\label{index:maintheorem-800003}\label{ar:floor}
Suppose a site partition $\lambda$ occurs in $G_{m,r}$ in degree $m-r+s_r+e$, with $r\ge2$. Then $e\ge0$ and $\lambda_1\ge r-e$. At $e=0$ only the trivial site type is possible, and $r\le3$.
For $r\ge4$ and $e=1$, only the trivial site type is possible and $r=4$.

In particular all four-slot minimal equations have degree at least $m+3$. In that degree the entire space is
\[
 G_{m,4}[m+3]=
 \begin{cases}
  0 & m<9,\\
  \sgn_4\otimes(\det V)^6\Sym^{m-9}V & m\ge9,
 \end{cases}
\]
with trivial site action. For three slots the entire part of degree $m+1$ is given by Theorem~\ref{ar:first} and the display following it, and is zero for $m<5$.
\end{maintheorem}

\begin{maintheorem}\label{index:maintheorem-800004}\label{ar:six}
For six sites and any number $s$ of slots the complete generator counts are
\[
\begin{array}{c|ccc}
&\text{one slot}&\text{two slots}&\text{three slots}\\\hline
\text{degree six}&64s&5\binom{s}{2}&0\\
\text{degree seven}&0&12\binom{s}{2}&2\binom{s}{3}.
\end{array}
\]
There are no other degrees or arities. In particular the minimum site count requiring four slots is between seven and nine.
\end{maintheorem}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Space&Method&Section\\\midrule
All site types & Fix one slot and evaluate the others on distinct sites & \ref{ar:tuples}\\
Site invariants & Restrict a polynomial alternating form to pencils of curves & \ref{ar:pencil}\\
One site distinguished & Split the leading terms at the distinguished site & \ref{ar:marked}\\
All types in low degrees & Compare the linear terms in a relation on $r+1$ sites & \ref{ar:degree}\\
All types at six sites & Count the remaining exterior monomials over a polynomial ring & \ref{ar:check}\\
\bottomrule
\end{tabularx}
\end{center}

We use the slot sign theorem Theorem~\ref{main}. It says that $\mathfrak S_r$ acts by sign on $G_{m,r}$ and that $M_{m,r}=0$ for $r>m$. The lower bound on the space for $m\ge c_r-1$ comes from Theorem~\ref{unbounded}. With $X_j=(x_j,y_j)$, $T_i=(u_i,v_i)$ it gives the highest weight vector
\begin{equation}\label{ar:F}
 F_{m,r}=\prod_{i<j}(v_j-v_i)\,P[u_1,\ldots,u_r],
             \qquad P(z)=\prod_{a=1}^m(z-x_a),
\end{equation}
using the divided difference of order $r-1$. Under $\mathrm{GL}_2$ it generates $(\det V)^{c_{r-1}}\Sym^{m+1-c_r}V$ with the slot sign and trivial site action. We prove the converse in Theorem~\ref{ar:first}.

\section{A presentation by polynomial tuples}\label{ar:tuples}
Put $k=r-1$. Translate the last slot to zero and denote the translated sites again by $X_i$. This removes two free variables, with no change to the minimal spaces. Put $A=\C[X_1,\dots,X_m]$, $B=\C[x,y]$, $E=(x,y)\subset B$, and write $U=\C^m$ with basis $e_i$. Use the column $[f]=\sum_i f(X_i)e_i$ for $f\in B$. Define
\begin{equation}\label{ar:D}
 D_k=\left\{a\in A\otimes\bigwedge^k U:
       a\in\left(\prod_i(X_i)\right)\otimes\bigwedge^k U,\
       a-(ij)_U a\in(X_i-X_j)\otimes\bigwedge^k U\text{ for all }i,j\right\}.
\end{equation}
Here $(ij)_U$ permutes the exterior basis alone. The site group acts on both the coefficients and the basis. The first condition means that every entry vanishes when any one site is zero, by independence of the sites. Write $R_f$ for the operator multiplying an entry on $I$ by $\sum_{i\in I}f(X_i)$.
\begin{proposition}\label{index:proposition-800001}\label{ar:pres}
After suppressing the slot sign,
\[
 G_{m,k+1}\simeq
 D_k\Big/\left(\sum_{f\in B}[f]\wedge D_{k-1}
                  + A_+D_k+\sum_{f\in E} R_f D_k\right).
\]
This is an isomorphism of graded site and plane representations.
\end{proposition}
\begin{proof}
Take the sign part on the first $k$ slots. This retains the full minimal space. Evaluating an alternating polynomial gives a tuple on the $k$-subsets, using increasing order. Its kernel is exactly the equations missing the last slot, since repetitions give zero. Without the first condition in \eqref{ar:D}, the transposition conditions characterize these tuples. Here is the interpolation argument. Write the entries on ordered injections with the orientation sign. Lift them to permutations by forgetting the remaining positions. The congruences for permutations are sufficient for polynomial interpolation by the determinant theorem of \cite{V}. In detail, multiply the entries by permutation signs and extend by zero off the bijections. In the surjective part of the congruence module of \cite{V}, each pair occurs twice on a bijection, so the only required divisibility is the given difference. The determinant generators give a polynomial times the permutation sign on the bijections. Remove the sign and average over the forgotten positions. Power sums in these positions are the total power sums minus those on the retained positions. They generate the multisymmetric polynomials, so this removes the extra arguments. Alternating the retained ones gives the required lift. This argument also works at $k=0$ by taking scalars.

The last slot can be assigned precisely when one site is zero. Thus the lift is an equation on all slots precisely when the first condition holds. Alternating an equation missing one of the first $k$ slots, multiplied by a monomial in that slot, gives $[f]\wedge D_{k-1}$ up to a nonzero constant. Conversely every such wedge arises this way.

For the remaining positive multiples we use the sign theorem once more. Before quotienting by $\mathfrak n$, the module modulo missing slots is generated by signs by graded Nakayama and averaging. This remains true on the first $k$ slots after translation. The alternating projection of a multiple of such a generator replaces its multiplier by the symmetric average. The positive invariant ideal is generated by site variables and positive power sums on the retained slots. These act as stated.
\end{proof}

\subsection*{Two consequences of interpolation}
If $a$ has site sign then at $X_i=X_j$ the action on coefficients is trivial. The congruence requires $(ij)_U a=a$, whereas the sign gives $(ij)_U a=-a$. Thus every entry vanishes on the big diagonal of $0,X_1,\ldots,X_m$. By Haiman's theorem \cite[Corollary 3.8.3]{H} that ideal is generated by determinants alternating in all $m+1$ points, specialized at the origin in one position. Translation justifies the specialization. Write $a$ as a sum of such determinants times polynomial tuples and project to sign. The remaining tuples are site-invariant. They are sums of wedges of columns with symmetric site coefficients. Indeed the entry on the first $k$ positions is alternating there and symmetric in the other positions. Eliminate the latter variables by the power sums as in Proposition~\ref{ar:pres}, and expand the alternants into determinants. Each summand of $a$ is now in $[f]\wedge D_{k-1}$ for some first column $[f]$, since the determinant on all points already enforces every vanishing condition. This proves the assertion about the site sign.

For a second consequence put $Z=X_m$. In the quotient by $\mathbf 1\wedge D_{k-1}$, where $\mathbf 1=[1]$, every element has a unique representative supported on subsets of $[m-1]$. Indeed if $\iota$ denotes contraction with $e_m^*$, take
\[
                          a-\mathbf 1\wedge\iota a.
\]
This is the exterior projection sending $e_m$ to $-\sum_{i<m}e_i$ and fixing the other vectors. At $X_i=Z$ an invariant exterior tensor uses $e_i,e_m$ only through $e_i+e_m$. Its projection therefore has no entry involving $i$. This verifies the congruences for the projected tuple. The others follow by equivariance on the first $m-1$ sites. The kernel on $D_k$ is precisely $\mathbf 1\wedge D_{k-1}$, since on the kernel one can use contraction with the invariant functional having every entry $1/m$. This contraction preserves $D$.

Thus a normalized tuple satisfies the conditions on the first $m-1$ sites, vanishes at $Z=0$, and each entry vanishes when any site in its index set equals $Z$. Columns now act by the differences $f(X_i)-f(Z)$. When $k=m-1$ the only entry is the big diagonal ideal on $0,X_1,\ldots,X_{m-1},Z$. Its alternating generators are invariant under $\mathfrak S_{m-1}$ after including the sign of the exterior index. Modulo $A_+$ they span. For $m\ge3$ we have $m<c_m-1$, so Theorem~\ref{ar:first} excludes them. With the previous bound $r\le m$ this proves Theorem~\ref{ar:sign} once we establish Theorem~\ref{ar:first}.

\section{Alternating forms on a pencil of curves}\label{ar:pencil}
Write $E_a=(x,y)^a$ as a graded vector space, with $E_1=E$ and $E_0=B$. For $a\ge1$, $h,d\ge0$ let $J(a,h,d)$ denote, locally in this section and the next, the quotient of
\[
                    \bigwedge^h E_a\otimes\Sym^d E
\]
by the span of the expressions
\begin{equation}\label{ar:moving}
 \sum_{i=0}^d (fL_i)\wedge b\otimes L_0\cdots\widehat L_i\cdots L_d,
 \quad f\in E_{a-1},\quad b\in\bigwedge^{h-1} E_a,\quad L_i\in E.
\end{equation}
The factors on the right of the tensor product are in the symmetric algebra of the vector space $E$. For $h=0$ there are no relations.
\begin{lemma}\label{index:lemma-800001}\label{ar:letters}
Set $w(a,h)=ha+\binom h2$. Then
\[
             J(a,h,d)=0\quad(d<w(a,h)),\qquad
             \dim J(a,h,w(a,h))\le1 .
\]
In total degree the space is zero below $d+w(a,h)$, with dimension at most $\max(0,d-w(a,h)+1)$ in that degree.
More generally a wedge of elements of orders $j_1,\ldots,j_h$ maps to zero, with every symmetric coefficient, if $\sum j_i>d$. The order is the least total degree of a monomial occurring.
\end{lemma}
\begin{proof}
For $h=0$ the assertions are immediate. Take a dual functional in any fixed total degree and pair it with $L^d$ in the symmetric factor. This gives an alternating form $\omega_L$ on $E_a$ polynomial of degree $d$ in the coefficients of $L$. Polarization of \eqref{ar:moving} says exactly that
\[
                 \omega_L(fL,b)=0\qquad(f\in E_{a-1}).
\]
All arguments may be truncated above an order $D$ larger than the fixed total degree and $a+h$. Use the algebra $\C[x,y]/(x,y)^{D+1}$.

Choose $P,Q\in E$ with independent linear parts. They form coordinates in the truncated algebra by inversion degree by degree. Over the line $L=sP+tQ$ we have the following quotient bundle on $\PP^1$:
\begin{equation}\label{ar:split}
                E_a/L E_{a-1}\simeq\bigoplus_{j=a}^D\OO(j).
\end{equation}
Indeed in $P,Q$ degree $j$ the quotient sends a binary form $H$ to $H(-t,s)$. Its kernel is exactly the multiples of $sP+tQ$ in that degree. The construction is compatible with the order filtration.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\foreach \i/\j in {0/2,1/3,2/4,3/5,4/6}{
 \pgfmathsetmacro{\xx}{2.06*\i}
 \draw[sea,fill=pale,rounded corners=2pt] (\xx,0) rectangle ++(1.65,.86);
 \node at (\xx+.825,.43) {$\OO(\j)$};
}
\draw[rust,thick,decorate,decoration={brace,mirror,amplitude=4pt}] (0,-.12)--(5.77,-.12);
\node[below,text=rust] at (2.88,-.31) {$2+3+4=9$};
\node[anchor=west] at (10.1,.43) {$\cdots$};
\draw[->,sea] (5,1.75)--(5,1.02);
\node[above] at (5,1.75) {$H(P,Q)\longmapsto H(-t,s)$ in each order};
\end{tikzpicture}

\small For $a=2$ and $h=3$, the first possible component uses three different orders.
\end{center}

The form is a section of the dual of the $h$th exterior power of \eqref{ar:split}, twisted by $\OO(d)$. Its component on distinct indices $j_1',\ldots,j_h'$ is a section of $\OO(d-\sum j_i')$. Thus every nonzero component needs $\sum j_i'\le d$. The least sum is $w(a,h)$, and the order filtration gives the further vanishing in the statement. Every $L$ with nonzero linear part belongs to such a pencil. These $L$ are dense and polarization recovers the functional.

For the total degree assertion, test against $L^d$ and wedges of monomials in $P,Q$ belonging to distinct orders. Every term in such a test has degree at least $d+w(a,h)$. At this degree only the first $h$ orders can contribute and the test depends only on the linear parts of $L,P,Q$. Thus restriction to the single pencil $sx+ty$ detects the whole dual in that degree, inside $H^0(\OO(d-w(a,h)))$. For $h=0$ this is simply the homogeneous degree $d$ part of $\Sym^d E$.

At $d=w(a,h)$ only the first $h$ indices contribute. On each pencil their coefficient is constant. To compare constants, fix a volume form on the space of linear parts and normalize $\det(P_1,Q_1)=1$, where the subscripts mean the linear parts. At $L=P$ the scalar is
$\omega_P(Q^a,Q^{a+1},\ldots,Q^{a+h-1})$.
Changing $Q$ with the same normalization changes its image modulo $P$ by terms of order at least two. The resulting triangular matrix on the first $h$ orders has diagonal one. Thus the scalar at $P$ is intrinsic. At $sP+tQ$ use a companion $uP+vQ$ with $sv-tu=1$ to read the same constant. Any two independent linear parts lie on a common pencil, and dependent ones can be joined through a third. The functional is determined by a single scalar, even on a sum of total degrees, by using a common truncation. This proves the lemma.
\end{proof}

For site invariants the lemma applies directly with $a=1$, $h=k$, $d=m-k$. Indeed a tuple fixed by the site group is determined by its entry on $[k]$. That entry is alternating on the chosen sites and symmetric on the others, with positive order at every site. Conversely these conditions give a tuple satisfying the congruences. Hence the space is $\bigwedge^k E\otimes\Sym^{m-k} E$. Wedging by a column is \eqref{ar:moving} up to a nonzero normalization. The condition $m-k\ge c_k$ gives $m\ge c_{k+1}-1$.

\section{One distinguished site}\label{ar:marked}
Take the normalized tuples of Section~\ref{ar:tuples} with $Z=(z_1,z_2)$. Write $R=\C[z_1,z_2]$, $\mathfrak a=(z_1,z_2)$ and
\[
                 L=\ker(E\otimes R\longrightarrow R),\quad T\mapsto Z,
\]
where the map substitutes $Z$ for the plane variable $T=(x,y)$ of the polynomial. Taking invariants of the other sites, put $d=m-1-k$. For $0\le k\le m-1$ the module in exterior degree $k$ is
\begin{equation}\label{ar:module}
       \left(\bigwedge_R^k L\ \cap\
        \mathfrak a(\bigwedge^k E\otimes R)\right)\otimes_\C\Sym^d E .
\end{equation}
As before this follows by reading a single entry. To justify the exterior power over $R$, the vanishing at each active position means contraction by evaluation at $Z$ is zero. In the following basis the kernel of contraction is precisely the exterior power displayed.

For every monomial $T^\alpha$ of degree at least two choose $b$ with $\alpha_b>0$ and set
\[
        M_\alpha=T^\alpha-T_b Z^{\alpha-e_b},\qquad W=xz_2-yz_1.
\]
The $M_\alpha$ and $x,y$ form a basis of $E\otimes R$. Evaluation kills the $M_\alpha$, leaving the row $(z_1,z_2)$ on the last two vectors. The kernel in exterior degree one there is freely generated by $W$, and in degree two it is zero. This proves \eqref{ar:module} and shows that $L$ is free with basis $M_\alpha,W$.

Filter by order in $Z$ in the ambient free module. At order $q\ge1$ the two parts of the associated graded of \eqref{ar:module} are
\begin{align}
 &\bigwedge^k E_2\otimes\Sym^d E\otimes R_q,\label{ar:high}\\
 &W\wedge\bigwedge^{k-1} E_2\otimes\Sym^d E\otimes R_{q-1}.\label{ar:low}
\end{align}
Here $R_i$ denotes homogeneous polynomials of degree $i$. The summands have different numbers of linear arguments, and the leading terms of the $M_\alpha$ are distinct monomials. In particular no cancellation between these two parts raises the order.

For $f\in E$ the column on the normalized space acts on a passive argument $L_i(T)$ by
\[
                     L_i(T)\longmapsto (f(T)-f(Z))L_i(T).
\]
Its leading action is multiplication by $f(T)$, landing in $E_2$. Every source vector of \eqref{ar:moving} lifts by the displayed basis in the same order $q$, including the source with one $W$ whenever $k\ge2$. Thus the graded quotient by these columns is a quotient of the sum of
\[
     J(2,k,d)\otimes R_q,\qquad
      W\wedge J(2,k-1,d)\otimes R_{q-1}.
\]
For $k=1$ the second space has no column relations in this bound. Only $q=1$ is needed after taking the quotient by the site variables, since all terms at higher orders factor by a coordinate of $Z$ already in \eqref{ar:module}. All filtrations are finite in each total degree. Taking invariants is exact in characteristic zero.

The costs in Lemma~\ref{ar:letters} are $c_{k+1}-1$ and $c_k-1$, respectively. Hence $d\ge c_k-1$ is necessary. At this value only \eqref{ar:low} contributes and its dimension after quotienting is at most one. Since $m=d+1+k$, this proves Theorem~\ref{ar:first} by \eqref{ar:F}. It also completes the proof of Theorem~\ref{ar:sign}.

For general $m$ above the threshold, the least possible total degree in \eqref{ar:low} is $2+d+c_k-1=m+\binom k2$, where the two comes from $W$. Its dimension there is at most $d-(c_k-1)+1=m+2-c_{k+1}$. In \eqref{ar:high} the corresponding bound on degree is $1+d+c_{k+1}-1$, strictly larger. Thus the known family \eqref{ar:F} exhausts the first degree in both fixed spaces.

\section{The first degrees without site symmetry}\label{ar:degree}
\begin{proof}[Proof of Theorem~\ref{ar:floor} through $e=0$]
Write $\Delta_I$ for the ideal of the big diagonal on the origin and the sites of a subset $I$. The quotient by the unit column alone has a useful description in exterior degree $r$ instead of $r-1$. Send $a$ to $b=\mathbf 1\wedge a$. Its image consists exactly of the tuples satisfying
\begin{equation}\label{ar:cycle}
     \mathbf 1\wedge b=0,\qquad
     b_I\in \Delta_I\prod_{j\notin I}(X_j)\quad (|I|=r).
\end{equation}
Indeed the first map has the kernel already computed by invariant contraction. A component containing both $i,j$ vanishes when $X_i=X_j$ by the transposition condition. Independent variables give the product with the remaining point ideals. Conversely for a component containing $i$ but missing $j$, take the equation on $I\cup\{j\}$ at $X_i=X_j$. All terms except the two exchanged components vanish. This proves the remaining congruence. Thus $b\in D_r$ and invariant contraction supplies its preimage.

By the big diagonal theorem $\Delta_I$ is generated by determinants of $r$ nonconstant monomials on $I$. Expanding an alternating determinant at the origin gives precisely these generators. This gives the lower bound on degree. Moreover in degree $m-r+s_r+e$, each generator of the ambient direct sum of the entry ideals, multiplied by a monomial of the remaining degree, is fixed by permutations of at least $r-e$ of its active sites. Indeed at most $e$ active sites occur in the multiplier. On the others the determinant sign cancels the sign of the exterior basis vector. The branching rule and complete reducibility give the first row bound on the subquotient.

Suppose $e=0$. Fix an ordered list of $r-2$ monomials of degree at least two completing $x,y$ to a set of least possible degree sum. Denote the determinant coefficient in $b_I$ for this list by $g_I$, using $x,y$ first and a fixed monomial order for the rest. These coefficients are well defined since different sets have disjoint monomial supports on the active sites. Each $g_I$ is multilinear on the complementary sites. We show that it is a single symmetric tensor, independent of $I$ under relabelling.

Fix $r-2$ positions $H$ for the higher monomials in their given order and three other positions $i,j,l$. Extract their specified higher monomials on $H$ in the equation on $H\cup\{i,j,l\}$ in \eqref{ar:cycle}. An omitted position can carry only a linear monomial. Writing $[i,j]=x_i y_j-y_i x_j$, we obtain
\[
    [i,j]g_{H\cup\{i,j\}}-[i,l]g_{H\cup\{i,l\}}
                     +[j,l]g_{H\cup\{j,l\}}=0 .
\]
Set $X_j=X_l$ and cancel $[i,j]$. This identifies the first two tensors under exchange of $j,l$. The same holds for any exchange of an active and a passive site, since $H$ may be any $r-2$ of the common active sites. With one active site as intermediary these exchanges permute any two passive sites and restore the active set. For $m=r$ there are no passive arguments. This proves the assertion, so the whole space in this degree is fixed by the site group.

The sum $1+2+\cdots+(r-1)+1=r+\binom{r-1}2$ bounds $s_r$ from above by using $x,y,x^2,\ldots,x^{r-1}$. For $r\ge4$ replacing $x^{r-1}$ by $xy$ improves it strictly. The first degree for the invariant part therefore excludes $e=0$ in these arities. For $r=3$ we have $s_3=4$, giving the assertion about three slots.
\end{proof}

\subsection{One further degree}
We need the following elementary injectivity. Write $Q=\Sym^2 V$. Then
\begin{equation}\label{ar:binary}
  V\otimes\bigwedge^2 Q\longrightarrow\Sym^3 V\otimes Q,\qquad
       l\otimes(u\wedge v)\longmapsto lu\otimes v-lv\otimes u
\end{equation}
is injective. In the basis $x^2,xy,y^2$ the kernel would give a skew matrix of linear forms killing $(x^2,xy,y^2)^{\mathsf t}$. The triple of its signed off-diagonal entries is proportional over the fraction field to that column. Since the entries of the column have no common factor, the proportionality factor is polynomial and the degrees force zero.

\begin{proof}[Completion of the proof of Theorem~\ref{ar:floor}]
Take $r\ge4$ and $e=1$. We prove that the space \eqref{ar:cycle} in this degree has only the trivial and standard site types. Take its sum of isotypic components with $\lambda_1\le m-2$. All maps to representations built from a single permutation index with trivial coefficient spaces vanish on this sum. We show that every tuple $b$ in the sum is zero.

Call the sites of $I$ active in $b_I$ and the others passive. If a passive site $z$ has degree at least two, its degree is two. Fix $z$ and extract this quadratic part only from the entries with $z\notin I$. The result satisfies \eqref{ar:cycle} on the remaining sites, since one can use all equations avoiding $z$. It is in their least possible degree. By the preceding argument it is symmetric in these sites. Taking all $z$ gives a map to copies of the permutation representation. Thus every passive site is linear.

In each entry use the big diagonal theorem once more. With a chosen order of the active positions the expansion has the form
\[
  b_I=B_I+\sum_{u\in I}\sum_{\alpha}
                     L_{I,u,\alpha}(X_u)\,\Delta_\alpha(I).
\]
Here $B_I$ is a linear combination of determinants of degree $s_r+1$, $\Delta_\alpha$ are the ordered determinants of degree $s_r$, and $L_{I,u,\alpha}$ are linear forms. All coefficients are multilinear tensors on the passive positions. The change of sign of an ordered determinant accounts for the change of orientation of the entry. No component has three active sites of degree one.

Fix $r-2$ active sites $H$ and monomials of degree at least two there. In the remaining positions take degree one everywhere. The two remaining active sites occur through their bracket. The same three-term equation as above shows that its coefficient is symmetric in the passive sites and unchanged when either of these two active sites is exchanged with a passive one. This statement applies to each specified set of higher monomials.

For $u,v\in I$ subtract the transform of this entry by the active transposition $(uv)$, including the orientation sign. The difference is
\begin{equation}\label{ar:difference}
 \sum_\alpha (L_{I,u,\alpha}-L_{I,v,\alpha})(X_u-X_v)
                         \,\Delta_\alpha(I).
\end{equation}
We claim that all coefficient differences are uniquely determined by the preceding bracket coefficients. To see this, choose the two degree-one positions outside $u,v$. Take degree three at $u$ and two at $v$, and fix monomials of degree at least two on the other positions. In a least-degree determinant the two linear columns have already been used. Hence only the multiplier at $u$ can contribute, and the original columns at $u,v$ are quadratic. For the fixed remaining monomials the map on their coefficients is precisely \eqref{ar:binary}, up to the signs from ordering the columns. Every least-degree determinant has at least two quadratic columns since $r\ge4$. Varying the specified monomials therefore recovers every difference in \eqref{ar:difference}.

It follows that the differences are symmetric tensors on the passive positions. For fixed $u,v$ they are also independent of $I$ under relabelling the passive arguments. Indeed to exchange any active site other than $u,v$ with a passive one, use it as one of the two degree-one positions in the recovery just given. The bracket coefficients agree under the exchange. We obtain an equivariant family $D_{uv}$ in a fixed coefficient space with trivial site action. These values are antisymmetric in $u,v$ and satisfy $D_{uv}+D_{vw}=D_{uw}$ since any triple fits inside a common $I$. Thus $D_{uv}=D_u-D_v$ with $D_u=m^{-1}\sum_{v\ne u}D_{uv}$. The map to the list of $D_u$ vanishes by the choice of isotypic components. Hence every entry is alternating in its active arguments.

Expand now into alternating determinants alone. For each list with two linear monomials the bracket comparison identifies all its coefficients under relabelling, since the active arguments alternate. This is an equivariant projection to trivial representations, so these terms vanish. For a list with just one linear monomial, fix the other $r-1$ monomials on $r-1$ sites. The equation on those sites and two further sites identifies the two possible choices of the linear active site, with its argument exchanged with the passive one. Indeed a term omitting one of the fixed positions would be nonlinear at a passive site. Here is the symmetry argument in detail. With the higher list fixed, the tensor has a distinguished linear argument and the arguments of a passive set $P$. It depends only on $P$, since the active positions alternate. Fix all but one of the passive sites and call the last one $j$. Write $T_j$ for this tensor with the distinguished and last arguments displayed. For any other available $i$ the equation says $T_j(u,v)=T_i(v,u)$ for those two arguments. There are at least three available indices, so comparison through a third gives equality without the swap as well. Hence the distinguished argument can be exchanged with every passive argument and the tensor is independent of the labels. When $P$ is empty this holds directly. As the active arguments alternate, the coefficients are again invariant under relabelling and must vanish. A determinant with no linear monomial would require degree at least $s_r+2$ since it omits both linear monomials. This proves the claim about the site types.

For $r=4$ we have $s_4=6$, so $e=1$ gives the first fixed-space degree in Theorem~\ref{ar:first}. There is no standard part there. For $r\ge5$, $s_r$ is at least two below $r+\binom{r-1}2$ by the replacement in the preceding proof. Thus both fixed spaces vanish at $e=1$ in these arities.
\end{proof}

\section{The complete ideal for six sites}\label{ar:check}
We prove Theorem~\ref{ar:six}. Number the sites $0,\ldots,5$ and translate site zero to the origin. In each slot take the separate products with a choice of one coordinate difference at each site. In a pair use the coefficients of $z^j$, $0\le j\le4$, of \eqref{ar:F} after replacing the first coordinate everywhere by the first coordinate plus $z$ times the second. For each site $i$ omit it from the pair formula and multiply by
$(v_1-y_i)(v_2-y_i)$, using the coefficients $j=0,1$ of the resulting expression. Finally take the coefficients $j=0,1$ on each triple in \eqref{ar:F}. All these polynomials vanish on assignments. Minimality within their respective sets of slots follows from Theorem~\ref{gen} and Theorem~\ref{unbounded}. The subset decomposition in Theorem~\ref{formula} gives the counts once generation is proved.

Let $I_r$ be the ideal of these polynomials on $r$ slots. It is stable under substituting zero in a slot. Indeed the resulting equation uses at most two slots, where the list is complete. Project to polynomials positive in every slot by applying one minus evaluation at zero in each position. This projection commutes with the alternating projection, and both preserve the ideal. In the polynomial ring their joint image is
\[
                 A\otimes\bigwedge^r E ,
\]
where $A$ now uses the five nonzero site labels. It suffices to prove equality with the assignment ideal in this image for $1\le r\le6$. Induct on $r$, using the slot sign theorem. Subtracting the positive projection from an alternating equation leaves only equations on fewer slots, and equality on alternating minimal generators suffices by graded Nakayama. We include $r=6$ as an independent check of the final arity.

\subsection*{Dimension test}
Fix the total second degree, counting both site and slot variables. The projected quotient is a finite graded module over $\C[x_1,\ldots,x_5]$ by the monic separate equations. Over the fraction field the first slot coordinates split into the six choices. At each such choice the product using the second coordinate at that site and the first at all others forces the correct second coordinate. The generic positive alternating rank in all second degrees is therefore
\[
                        \frac{\binom5r}{(1-t)^5}.
\]
Positive support removes the origin and alternation selects the subsets of the remaining labels. An upper bound by this same series after setting the five site first coordinates to zero proves equality. In each second degree graded Nakayama gives a surjection from a free module of the generic rank. Its kernel is torsion and hence zero. The proposed quotient then embeds in its generic fibre, where the desired equality holds.

\subsection*{Exterior reduction}
Write $u,v$ for the slot coordinates. At zero site first coordinates reduce to the twenty columns
\[
                    u^i v^j,\qquad 1\le i+j<6.
\]
Indeed the separate equations include $u^6$ and, for $0\le i\le5$,
\[
                         u^i v\prod_{a=1}^{5-i}(v-y_a).
\]
These are monic reductions of higher terms. We work in the free module on the exterior monomials of these columns over $\C[y_1,\ldots,y_5]$. The following operations give relations there.

\begin{itemize}
\item Project a listed equation to positive support and alternate. In a tensor expansion discard terms with a constant slot, then take the wedge of the columns and reduce. The omitted common normalization is invertible.
\item Wedge a relation with one more column. Within an arity, multiply by a power sum of a nonconstant slot monomial, which replaces one column at a time by its product with that monomial and sums.
\item Multiply by site monomials and take linear combinations. In particular two leading terms on the same exterior monomial can be cancelled at their least common multiple.
\end{itemize}
Each operation is valid in the ideal. The reductions themselves only subtract separate equations. The program uses a subset of these operations. It needs no assertion of completeness for the reductions or the pairs selected.

\begin{center}\small
\begin{tabular}{rrrrrrr}
\toprule
Slots&1&2&3&4&5&6\\\midrule
Leading terms&120&909&2942&6777&16256&38760\\
Numerator with denominator $(1-t)^5$&5&10&10&5&1&0\\
\bottomrule
\end{tabular}
\end{center}

Here are details for reproducing the finite certificate. Use the prime $1\,000\,003$. List the columns by increasing total degree and then increasing $v$ exponent, starting at bit zero. Compare terms first by the integer mask of their exterior monomial and then by the integer $\sum_{i=1}^5 b_i 256^{i-1}$ for $y^b$, taking the largest term. This is a module monomial order on the degrees used, with no carries. The files \texttt{gens.py} and \texttt{exterior.cpp} produce the leading terms by the operations above. All inputs are integral. A rank lower bound modulo the prime is valid over the rationals in every bidegree.

For a fixed exterior monomial retain the monomials in the site variables which are indivisible by every corresponding leading term. For the first exponent, split the nonnegative integers into intervals starting at zero and at all exponents in the forbidden list. On each interval retain the constraints whose first exponent is at most its lower endpoint, delete the first coordinate and recurse. Multiply the answer by the geometric sum over the interval. Multiply the result for the exterior monomial by $t$ to the sum of the second exponents of its columns. The sum over masks gives the displayed numerator, as verified in \texttt{hilb.py}. The resulting upper bound is the generic series in every arity. This proves the theorem.

\begin{research}\label{index:research-800001}
For $r\ge4$, which nonhook site types with first row at most $m-3$ can occur below $c_r-1$? The two-site argument of Part IV excludes every other type.
\end{research}
\par\endgroup

\par\bigskip\Needspace{6\baselineskip}\phantomsection\addcontentsline{toc}{section}{\protect\textsc{IV. Hook exclusions and the sharp two-site threshold}}\begin{center}\large\bfseries IV. Hook exclusions and the sharp two-site threshold\end{center}\nopagebreak\label{partIV}
\begingroup
\let\cB\undefined
\newcommand{\cB}{\mathcal B}
\let\Tr\undefined
\newcommand{\Tr}{\operatorname{Tr}}
\let\Sym\undefined
\newcommand{\Sym}{\operatorname{Sym}}
\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\let\C\undefined
\newcommand{\C}{\mathbb C}
\let\cF\undefined
\newcommand{\cF}{\mathcal F}
\let\len\undefined
\newcommand{\len}{\ell}
\let\sgn\undefined
\newcommand{\sgn}{\operatorname{sgn}}
\let\PP\undefined
\newcommand{\PP}{\mathbb P}
\let\OO\undefined
\newcommand{\OO}{\mathcal O}
\let\cV\undefined
\newcommand{\cV}{\mathcal V}
\let\chh\undefined
\newcommand{\chh}{\operatorname{ch}}
\let\Ann\undefined
\newcommand{\Ann}{\operatorname{Ann}}
\let\one\undefined
\newcommand{\one}{\mathbf1}
\let\ii\undefined
\newcommand{\ii}{\mathcal I}
\let\cD\undefined
\newcommand{\cD}{\mathcal D}
\let\cA\undefined
\newcommand{\cA}{\mathcal A}
\let\kk\undefined
\newcommand{\kk}{\mathfrak m}
\let\VV\undefined
\newcommand{\VV}{V}
\let\Proc\undefined
\newcommand{\Proc}{\mathcal P}
\let\Z\undefined
\newcommand{\Z}{\mathcal Z}
\let\HH\undefined
\newcommand{\HH}{\mathsf H}
\let\RG\undefined
\newcommand{\RG}{R\Gamma}
\let\Det\undefined
\newcommand{\Det}{\det V}
\let\Alt\undefined
\newcommand{\Alt}{\operatorname{Alt}}
\let\gr\undefined
\newcommand{\gr}{\operatorname{gr}}
\section{The site representations}
Let $m$ ordered sites vary in the plane over $\C$. Each of $r$ labelled slots chooses any site, independently. The reduced ideal of this union of graphs is $J_{m,r}$. After extending the corresponding ideals on fewer slots, put
\[
 G_{m,r}=J_{m,r}\Big/\Big(\mathfrak n J_{m,r}+
               \sum_{i=1}^r J_{m,[r]\setminus i}\Big),
\]
where $\mathfrak n$ is the homogeneous maximal ideal. Thus the equations counted here need all $r$ slots. Write $V$ for the space of plane linear forms. Put
\[
 k=r-1,\qquad c_i=\binom{i+1}2,\qquad t_r=c_{r+1}+r,\qquad
 D=m+\binom{k}2+2k .
\]
The site and slot groups act separately. The slot action is by sign Theorem~\ref{main}.
\begin{maintheorem}\label{index:maintheorem-800005}\label{ts:hooks}
For all $r\ge2$ and $2\le p\le m-1$,
\[
 \boxed{\quad \operatorname{Hom}_{\mathfrak S_m}
       \big(\textstyle\bigwedge^p\mathrm{Std}_m,G_{m,r}\big)=0.\quad}
\]
Thus the only possible hook partitions on the sites are $(m)$ and $(m-1,1)$.
\end{maintheorem}

\begin{maintheorem}\label{index:maintheorem-800006}\label{ts:fixed}
For $r\ge2$ and $m\ge2$,
\[
 \boxed{\quad G_{m,r}^{\mathfrak S_{m-2}}\ne0
            \quad\Longleftrightarrow\quad m\ge c_r-1.\quad}
\]
At equality this entire fixed space is a line. For every $m\ge c_r-1$ its first degree is $m+\binom{k}2$, where the space is
$\sgn_r\otimes(\det V)^{\binom r2}\Sym^{m+1-c_r} V$
with trivial site action.
\end{maintheorem}

\begin{maintheorem}\label{index:maintheorem-800007}\label{ts:two}
For $r\ge2$, the site type $(m-2,2)$ requires $m\ge t_r$ and total degree at least $D$. Its multiplicity in degree $D$ is at most $m-t_r+1$ for $m\ge t_r$. At $m=t_r$ the multiplicity over all degrees together is at most one.
\end{maintheorem}
For two slots the bounds of Theorem~\ref{ts:two} are attained by Theorem~\ref{gen}. For four slots the two-row bound is $19$. In particular any occurrence at seven or eight sites must have first row at most $m-3$ and must be a nonhook.

By the branching rule, among the invariants fixing two sites, quotienting by the span of the two spaces fixing just one of them leaves exactly the types $(m-2,2)$ and $(m-2,1,1)$ when defined, once per copy. Indeed the two fixed lines of the standard representation span its invariants when $m\ge3$. Exchanging the distinguished labels acts by $+1$ for the first remaining type and $-1$ for the second, by the horizontal and vertical strip rules. At $m=2$ the quotient is zero. Theorems~\ref{ts:hooks} and \ref{ts:two} now give Theorem~\ref{ts:fixed} by the one-site result Theorem~\ref{ar:first}. For $m\le k+1$ use $G_{m,r}=0$ for $r>m$ and also for $r=m\ge3$ by Theorem~\ref{ar:sign} and Theorem~\ref{main}. In the two-site argument we may therefore take $d=m-2-k\ge0$.

\section{Alternating tuples}
Translate the final slot to zero. Write $X_i$ for the translated site vectors. Put $E_a=(x,y)^a\subset\C[x,y]$ and $E=E_1$. We use the presentation of Proposition~\ref{ar:pres}. The space $G_{m,r}$ with slot sign suppressed is a quotient of the following polynomial tuples $D_k$ of exterior degree $k$ on the sites.
\begin{itemize}
\item Each entry vanishes whenever any site is zero.
\item At $X_i=X_j$ the tuple is invariant under transposing the exterior indices $i,j$ alone.
\end{itemize}
Entries are evaluated on ordered lists of distinct indices with the exterior sign. The site group acts on indices and variables together. The relations include positive site multiples and wedges of elements of $D_{k-1}$ by columns $[f]=(f(X_i))_i$ for every polynomial $f$, including the constant column. These relations suffice here.

For a list $b$ of polynomials in $E$ write $[I]_b$ for the determinant of their values on the list $I$ of points, with points as rows. Use determinant normalization of exterior powers. We write $L^d$ for the product of $L$ on $d$ passive points. These products span $\Sym^d E$ by polarization.

\subsection*{The cost of alternating columns}
We use Lemma~\ref{ar:letters}. For clarity, write $J(a,h,d)$ for the quotient of $\bigwedge^h E_a\otimes\Sym^d E$ by
\begin{equation}\label{ts:columns}
            (fL)\wedge b\otimes L^d,\qquad
 f\in E_{a-1},\quad L\in E,\quad b\in\bigwedge^{h-1} E_a .
\end{equation}
Polarizing in $L$ gives the relations in that lemma. Put $w(a,h)=ah+\binom h2$. The space is zero for $d<w(a,h)$ and has total dimension at most one at equality. Its first possible degree is $d+w(a,h)$, with dimension at most $d-w(a,h)+1$ when $d\ge w(a,h)$. In the dual, testing on $L^d$ gives an alternating form polynomial in $L$ killing all multiples $fL$. On a pencil with independent linear parts the bundle of allowed columns splits in distinct orders $a,a+1,\ldots$ with the corresponding degrees. The sum of the first $h$ is the cost $w(a,h)$.

\section{Excluding the hooks}
Fix a set $M$ of $p$ distinguished sites, $2\le p\le m-1$. We take sign on $M$ and invariants on its complement, called the ordinary sites. By the exterior power decomposition of the permutation representation, this tests the two hooks with legs $p-1,p$, each once. We work modulo the sum of the images of tuples invariant away from fewer than $p$ labelled sites, with all choices of those sites allowed. This sum contains no copy of the hook with leg $p$, by branching. All the projections used here are exact in characteristic zero.

\subsection*{Active distinguished sites}
Call a site active in an entry when it belongs to the exterior index and passive otherwise. A tuple with the stated symmetries vanishes when any two distinguished sites coincide. Indeed the site sign and the transposition condition give opposite actions on the value there.

Choose the largest number $j$ of active distinguished sites in a nonzero entry. Fix their set $H\subset M$ and put $S=M\setminus H$. Write $I$ for the list of $k-j$ active ordinary sites. The entry on $H,I$ vanishes on the big diagonal of the origin and $M,I$. In addition to the conditions already noted, two active sites cannot coincide. When an active ordinary site meets a passive distinguished one, the transposed entry is zero by maximality of $j$.

By \cite[Corollary 3.8.3]{H} the entry is therefore a sum of terms
\begin{equation}\label{ts:top}
             C(X_M)\,[S,H,I]_b\prod_{a\notin M\cup I} L(X_a).
\end{equation}
Here and below lists in set operations stand for their underlying sets. Indeed specialize one point of the big diagonal to zero by translation. Average with sign in $I$ and symmetrize the passive ordinary variables, taking positive degrees there. Symmetric multipliers on $I$ can be expressed using power sums on $S,H,I$ minus the sums on $M$. A full power sum times a determinant replaces one column at a time and sums. This gives \eqref{ts:top}.

For a fixed ordered set $S$ define $B_{S,k}(b,L)$ on any ordered index $J$ of size $k$ by
\begin{equation}\label{ts:basic}
         (B_{S,k})_J =
          \begin{cases}
             [S,J]_b \displaystyle\prod_{a\notin S\cup J} L(X_a),
                        &J\cap S=\varnothing,\\
             0,&\text{otherwise}.
          \end{cases}
\end{equation}
This belongs to $D_k$. Off $S$, simultaneous relabelling of the variables and indices preserves the tuple. When a site of $S$ meets an active one, the determinant vanishes. It is invariant under all permutations off $S$. Multiplication by $C(X_M)$ gives exactly \eqref{ts:top} in the chosen entry, and creates no entry with more than $j$ active distinguished sites. At level $j$ only $H$ can be the active distinguished set. Thus we can subtract the lifts for all $H$ and then project back to our symmetries. If $j>0$, the constant part of $C$ uses fewer than $p$ fixed sites and the other terms are positive site multiples. Descending in $j$ leaves only \eqref{ts:basic} with $S=M$ and constant coefficient. If $p+k>m$ this finishes the proof.

\subsection*{The last determinant}
Set $e=m-p-k\ge0$. With the fixed order of $M$, the remaining map from $\bigwedge^{p+k}E\otimes\Sym^e E$ by \eqref{ts:basic} factors through $J(1,p+k,e)$. In fact, for a list $b$ of length $p+k-1$, wedge $B_{M,k-1}(b,L)$ by a column $[f]$ on the left. With $M=(a_1,\ldots,a_p)$ subtract
\[
        \sum_{i=1}^p(-1)^{p-i} f(X_{a_i})
                    B_{M\setminus a_i,k}(b,L)
\]
using the inherited orders. This cancels all entries with a distinguished index. Each subtraction is allowed by the smaller number of fixed sites or by positive multiplication. On the remaining entries expansion in the first column gives $(-1)^p B_{M,k}((fL)\wedge b,L)$. This works also for $f=1$. It proves the factorization.

Now take a list $b$ of $p+k$ positive powers of $y$. The determinant in \eqref{ts:basic} is divisible by $y_{a_1}-y_{a_2}$. After division the tuple still belongs to $D_k$. The generalized Vandermonde retains every individual factor $y_i$ on its rows and all the differences between a distinguished and an active site. For transpositions off $M$ the quotient is still invariant under simultaneous permutation of indices and variables. If both indices belong to $M$ the exterior action fixes the support pointwise. Thus the tuple before division is a positive site multiple.

To finish, take any homogeneous functional on the remaining image and pair with $L^e$ in the passive factor. Its alternating form on $E$ kills $L\C[x,y]$ in each argument by the factorization. Truncate in degrees above the degree of the functional. Whenever the $x$ coefficient of $L$ is nonzero, $L,y$ give coordinates in the truncated algebra. Modulo $L$ the positive powers of $y$ therefore span the allowed arguments. The vanishing just proved gives zero for these $L$, hence for every $L$ by polynomiality. Polarization proves Theorem~\ref{ts:hooks}.

\section{Two distinguished sites}
We now use the normalization of Section~\ref{ar:tuples}. Denote the two distinguished sites by $Y,Z$. Use exterior indices on the sites, normalized by projecting away the index $Z$ modulo the constant column. A tuple of exterior degree $k$ has the following properties.
\begin{itemize}
\item Every entry vanishes if any site is zero. The entry vanishes also if a site in its index equals $Z$.
\item When two sites other than $Z$ coincide, exchanging their indices preserves the tuple, with the exterior signs.
\end{itemize}
The converse holds for these normalized tuples. Multiplication by any positive site polynomial is zero in the minimal space. Wedging a tuple of degree $k-1$ by the column with entries $f(T)-f(Z)$ also gives zero, for any polynomial $f$ on the plane and with $T$ running over the sites other than $Z$. These relations suffice for the upper bounds.

Take invariants on the $m-2$ ordinary sites and put $d=m-2-k$. The entry is alternating on the active variables and symmetric on the passive ones. Write $A$ for the entry indexed by $Y$ followed by $k-1$ ordinary sites and $B$ for the entry on $k$ ordinary sites. They determine the tuple.

\begin{lemma}\label{index:lemma-800002}\label{ts:lift}
Modulo the spaces fixing one site, every class has a representative with $A=0$. Such representatives are precisely the alternating entries $B$ on $k$ active points, symmetric on $d$ passive points, vanishing whenever any site is zero or an active point equals $Y$ or $Z$.
\end{lemma}
\begin{proof}
The entry $A$ vanishes on the big diagonal of the origin, $Z,Y$ and its $k-1$ active variables, denoted by $I'$. By the determinant theorem \cite[Corollary 3.8.3]{H} it is a sum of
\[
                  H(Y,Z)[Z,Y,I']_b L^{d+1}.
\]
Indeed translate one point of the big diagonal to zero and expand along it. Use positive powers at each passive point and symmetrize there. Alternating in $I'$ makes the remaining multipliers symmetric in $I'$. Express them by power sums, subtracting the contributions at $Y,Z$ from the power sums on the full list. Multiplying a determinant by a full power sum replaces one column at a time and sums, giving the asserted form.

Each summand lifts with the other entry, on the ordered list $I$ of $k$ active points, equal to
\begin{equation}\label{ts:liftterm}
                   H(Y,Z)[Z,I]_b L(Y)L^d .
\end{equation}
Without $H$ this is the tuple invariant on all sites except $Z$. Positive terms in $H$ are site multiples. Subtract these lifts. The congruences at an ordinary point equal to $Y$ now say precisely that $B$ vanishes if that point is active. All remaining conditions follow from the stated symmetries and vanishings.
\end{proof}

\section{Coincident distinguished sites}
Consider the restrictions $B|_{Y=Z}$ of Lemma~\ref{ts:lift}, temporarily omitting the passive factor $\Sym^d E$. Put $U=T-Z$ for each active point and write $Q$ for quadratic forms in $U$. An entry vanishes to second order at $T=Z$. Indeed its value at $T=Y$ and at $T=Z$ vanishes identically. Subtract the two identities and take the terms linear in $Y-Z$. Thus each active argument belongs to $E_2$ in $U$. Its value at $U=-Z$ is zero. Also every coefficient has order at least two in $Z$ since before restriction the entry belongs to $(Y)(Z)$.

\begin{lemma}\label{index:lemma-800003}\label{ts:leading}
All alternating expressions satisfying these three conditions lift. They are generated over $\C[Z]$ by elements of order two in $Z$. Their terms of order two, with $T$ as the independent active variable, are the following spaces. Omit rows with negative exterior index.
\begin{center}\small
\begin{tabular}{@{}cll@{}}\toprule
Quadratic arguments & Quadratic part, including coefficients in $Z$ & Other arguments\\\midrule
0 & arbitrary quadratic in $Z$ & $\bigwedge^k E_3$\\
1 & $[T,Z]H(T,Z)$ with $H$ bilinear & $\bigwedge^{k-1}E_3$\\
2 & $[T_1,T_2][T_1,Z][T_2,Z]$ up to scalar & $\bigwedge^{k-2}E_3$\\\bottomrule
\end{tabular}
\end{center}
Brackets of two plane vectors denote the determinant, and $T_1,T_2$ in the table are two vectors. Each row is alternated with the remaining arguments.
\end{lemma}
\begin{proof}
In $\C[Z]\otimes E_2$ in the variable $U$, keep the three quadratics. For each monomial $T_{i_1}\cdots T_{i_p}$ of degree $p\ge3$ take the column
\[
               (T_{i_1}-Z_{i_1})(T_{i_2}-Z_{i_2})T_{i_3}\cdots T_{i_p},
\]
with one choice of ordering. In $U$ these monic triangular columns complete the basis. They vanish at $U=-Z$ and lift by replacing $Z$ in the first factor by $Y$.

It remains to take the kernel of contraction by
$(Z_1^2,Z_1Z_2,Z_2^2)$ on the exterior powers of $Q$. In degree one this kernel is free on the two adjacent syzygies $(-Z_2,Z_1,0),(0,-Z_2,Z_1)$. In degree two it is free on the contraction of the volume element, since the three entries have no common factor. In degree three the kernel is zero. Requiring coefficients of order at least two therefore gives generators with coefficients of degree two in each case. In degree one these are the four bilinear multiples of $[U,Z]$. In degree two the contraction is the determinant of the three quadratic monomials on $-Z,U,U'$, which factors into the three brackets in the table up to sign. The change from $U$ back to $T$ preserves the leading terms in the table and the order filtration.

For explicit lifts of the generators with no quadratic argument use $Y_i Z_j$ as coefficient. For the other rows put
\[
 F(T)=(T-Y)\odot(T-Z)
\]
in the symmetric square, normalized so that $T\odot T$ has coordinates $T_1^2,T_1T_2,T_2^2$. The determinant of $F(0),F(T),F(T')$ lifts the generator with two quadratic arguments. For one quadratic argument take the three two-column minors of $F(0),F(T)$ and the polynomial $[T,Y][T,Z]$. At $Y=Z$ the minors are the three independent skew tensors in the quadratic monomials on $Z,U$, and $[U,Z]^2$ is a nonzero symmetric tensor. These four polynomials give the entire degree-two kernel in exterior degree one. All these lifts vanish when either distinguished site is zero or an active argument is zero or equals either distinguished site. Wedge with the lifted higher columns. This proves the lemma, including generation in order two.
\end{proof}

The classes vanishing on restriction contribute zero to the type $(m-2,2)$. Indeed the big diagonal argument of \eqref{ts:top} expresses them by \eqref{ts:basic} with $M=\{Y,Z\}$ modulo positive site multiples. The determinants change sign under exchange of $Y,Z$ and are invariant on the remaining sites. The $(m-2,2)$ line in those invariants has positive sign. We may therefore take the quotient by all classes vanishing on restriction. Since all the generators on the diagonal lift, a restriction of order at least three is now a sum of positive site multiples. It suffices to use the terms of order two, which we call the leading terms below. This use of generation also handles cancellation of the leading terms. Indeed the generators in the proof are homogeneous in $Z$ in the indicated triangular basis and every higher coefficient is a positive multiple.

\section{Eliminating the quadratic arguments}
In this section denote coordinates by $x,y$ and use $T,T'$ for two active points. All coefficients of order two refer to the restriction $Y=Z$. Fix pure passive factors $L^d$ with $L\in E$. We may suppose that the linear part $l$ of $L$ is nonzero, by density in each finite truncation.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\node[draw=sea,fill=pale,inner sep=6pt] (a) at (0,0) {$[T,Y][T,Z]$};
\node[draw=sea,fill=pale,inner sep=6pt] (b) at (5.6,0) {$f(T)l(T)\wedge [T,Z]^2$};
\node[draw=sea,fill=pale,inner sep=6pt] (c) at (11.5,0) {$f(T)l(T)\wedge l(T)^2$};
\draw[->,thick,sea] (a)-- node[above]{linear column} (b);
\draw[->,thick,sea] (b)-- node[above]{$Z\in\ker l$} (c);
\node[below,align=center,text=rust] at (5.6,-.4) {The lift contributes a factor $l(Z)$\\in order two.};
\end{tikzpicture}

\small The two-quadratic component is a line in the $Z$ and quadratic variables. Evaluation at any nonzero $Z$ detects it.
\end{center}

\subsection*{Two quadratic arguments}
Take the preceding exterior degree with $A=0$ and
\[
              B'=\left([T,Y][T,Z]\wedge b\right)L^{d+1},
\]
where $b$ is a wedge of $k-2$ lifted higher columns from Lemma~\ref{ts:leading}. Wedge by the difference column of a linear form $f$ independent of $l$. Remove the new $A$ by Lemma~\ref{ts:lift}, keeping the passive factor $L^{d+1}$ in that lemma. Each correcting term \eqref{ts:liftterm} has a factor $L(Y)$ and a determinant of order at least one in $Z$. Its leading term therefore vanishes at $Z\in\ker l$. Project the remaining order-two relation to two quadratic arguments by taking exactly degree two there and degrees at least three elsewhere. At any nonzero $Z$ in that kernel it gives, up to a nonzero scalar,
\[
                   f(T)l(T)\wedge l(T)^2\wedge b_0\ \otimes L^d ,
\]
where $b_0$ is the original wedge of higher monomials at $Y=Z=0$. The two quadratics are independent. Evaluation there is injective on the third row of the table because its bracket generator is nonzero at every nonzero $Z$. Consequently this row is eliminated modulo the first two. This step is omitted for $k=1$.

\subsection*{One quadratic argument}
Start with $B'=Y_i Z_j b L^{d+1}$, where $b$ consists of $k-1$ lifted higher columns. For a linear $f$ use the correction with entry on $I$, before the passive factors, equal to
\[
             \big(Z_j T_i(f(T)-f(Z))\wedge b\big)L(Y).
\]
Here $i,j$ are coordinate indices. This is a valid lift. In fact the wedge vanishes when any active point is zero or equals $Z$ and has the factor $Z_j$. Treat its coefficients in $Y$ as external parameters. Expanding in those parameters gives tuples invariant away from $Z$, multiplied by site polynomials. Evaluation of the first argument at $Y$ kills every column of $b$ there, leaving exactly the required entry on $Y,I'$.

After subtraction the part with one quadratic argument is
\[
 Z_j f(T)\big(Z_i l(T)-T_i l(Z)\big)\wedge b_0\ \otimes L^d.
\]
There is no term with two quadratic arguments. Choose $i$ so that the bracket in parentheses is a nonzero multiple of $[T,Z]$. Varying $j$ and $f$ spans all the bilinear factors in the table. This eliminates the second row modulo the first.

\section{The remaining column relations}
Write $h=k$ and $w=w(3,k)=c_{k+2}-3$. It remains to bound the quotient of
\[
        \C[Z]_2\otimes\bigwedge^k E_3\otimes\Sym^d E .
\]
Here $\C[Z]_2$ denotes homogeneous quadratics. First, the relations \eqref{ts:columns} for $a=3$ hold with each quadratic coefficient. To see this use the same source $Y_i Z_j b L^{d+1}$ as in the preceding paragraph, with $f\in E_2$. The displayed correction there still works and now contributes in order at least three. The new first column at order two is $f(T)L(T)$.

There are further relations, for every $j$, of the form
\begin{equation}\label{ts:extra}
                Z_j l(Z)\otimes b_0\otimes L^d=0
                    \qquad (b_0\in\bigwedge^k E_3).
\end{equation}
Indeed take the tuple with $B=Z_j b L(Y)L^d$, where $b$ now has $k$ lifted higher columns. Its $A$ entry is zero since these columns vanish at $Y$. As above, expanding their coefficients in $Y$ expresses this tuple by spaces fixing $Z$ and site multiples. Its order-two term is \eqref{ts:extra}.

For a functional in the dual, testing at $L^d$ now gives a quadratic functional in $Z$, with values in alternating forms on the columns. It annihilates $l(Z)$ times every linear form in $Z$. Thus it is evaluation at $(-l_y,l_x)$ times an alternating form polynomial of degree $d-2$ in $L$, where $l=l_x x+l_y y$. Indeed the three evaluation coordinates have greatest common divisor one in the polynomial ring on a finite truncation of $L$, so the scalar factors obtained over its fraction field are polynomial. For $d<2$ the functional is zero. The remaining form still annihilates $fL$ for every $f\in E_2$, by cancellation and density. It therefore belongs to the dual of $J(3,k,d-2)$. Under ordinary polynomial degree, a coefficient of $L$ on a monomial of degree $j$ has weight $j$ in this test. The two factors removed from the passive polynomials use only linear terms of $L$. Together with the quadratic in $Z$ this accounts for a total degree shift of four.

Consequently $d\ge w+2=c_{k+2}-1$ is necessary, with dimension at most one at equality. The first possible total degree is $4+(d-2)+w=D$, with dimension at most $d-w-1=m-t_r+1$ there. This proves Theorem~\ref{ts:two}.

\begin{research}\label{index:research-800002}
Does the site type $(m-2,2)$ occur at $m=c_{r+1}+r$ for every $r\ge3$?
\end{research}
\par\endgroup


\begin{thebibliography}{99}\raggedright
\bibitem{D} E. Ercan, \emph{Graphical descent in degree two for trivariate diagonal harmonics}, \href{https://doi.org/10.5281/zenodo.25773967}{doi:10.5281/zenodo.25773967}.
\bibitem{H} M. Haiman, \emph{Hilbert schemes, polygraphs and the Macdonald positivity conjecture}, J. Amer. Math. Soc. \textbf{14} (2001), 941--1006. \href{https://arxiv.org/abs/math/0010246}{arXiv:math/0010246}.
\bibitem{H2} M. Haiman, \emph{Vanishing theorems and character formulas for the Hilbert scheme of points in the plane}, Invent. Math. \textbf{149} (2002), 371--407. \href{https://arxiv.org/abs/math/0201148}{arXiv:math/0201148}.
\bibitem{V} E. Ercan, Haiman's vanishing conjecture, Schur positivity across ranks for Delta operators, and diagonal harmonics in superspace, \href{https://doi.org/10.5281/zenodo.25652837}{doi:10.5281/zenodo.25652837}.
\end{thebibliography}
\end{document}